\pdfoutput=1
\documentclass[11pt,a4paper]{article}
\usepackage[textwidth=6.5in,top=0.92in,bottom=0.96in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage{booktabs,tabularx}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage{color}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The geometric cost of task certainty},
  pdfauthor={Yingtao Chen},
  pdfsubject={Rectangle covers with quotas, inspection thresholds, and integer budgets under a fixed joint law},
  pdfkeywords={biclique covers, group quotas, local observations, Boolean rank, worst-case prediction}
}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem*{geometrylemma}{Geometric lemma}
\newtheorem*{structuretheorem}{Structure theorem}
\newtheorem*{weightlemma}{Weight realization lemma}
\newtheorem*{integerthm}{Integer overhead theorem}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{corollaryF}{Corollary F}

\title{\vspace{-1.5em}The geometric cost of task certainty\\[.3em]
\large Rectangle covers with quotas, inspection thresholds,\\
and integer budgets under a fixed joint law}
\author{Yingtao Chen\\\small\href{mailto:aqu.chen@gmail.com}{\texttt{aqu.chen@gmail.com}}}
\date{January 3, 2027}

\begin{document}
\maketitle

\begin{abstract}
A permit lets two agents choose tasks independently, each from a specified
set. Every resulting pair must be legal. The permits must jointly cover at least a
prescribed fraction of the legal pairs in each group defined by the agents'
local observations. How much does the joint law of the observations tell
us about the minimum number of permits?

We construct a layered relation $H_m$ on pairs of base-four strings of length
$m$. The row function inspects one position. For the column function, we bound
the number of preselected positions, the worst-case query depth, or the width
of positive certificates. Cost is the base-two logarithm of the minimum number
of permits. Under each of four quota rules, the Hausdorff distance between the
attainable cost set and an explicit interval is at most five bits. This holds
for the uniform output law and for a specified law with a rare group of
probability $2^{-m}$. One position on each side suffices to realize the latter
law. For fixed discard tolerance $0<\varepsilon\le1/2$, the minimum column
budget for attaining cost $m+O_\varepsilon(1)$ is $m/4+O_\varepsilon(1)$ under
group or row quotas and $m/2+O_\varepsilon(1)$ under column or two-sided
quotas. For rare events of probability $2^{-s}$ with integer $4\le s\le m$, the
corresponding thresholds are $s/4+O_\varepsilon(1)$ and $s/2+O_\varepsilon(1)$.

For $m=4k\ge12$, we fix the row function, the available column positions,
the rare rows, and the blocks containing rare cells. In each of two such
classes, the cost of retaining at least half of each group still varies
by $m/2+O(1)$ bits. The minimum number $P$ of blocks carrying at least half
the rare mass determines the cost of the entire cover to within $O(2^{-m})$.
Sort the rare-cell counts for the suffix labels in nonincreasing order.
The first index $j$ at which the partial sum reaches or exceeds half the
total determines the minimum bit width of a fixed-length permit index.
At depth 48, 60 bits suffice if and only if $j\le4{,}094$. Suppose the planner must reserve
enough capacity without exceeding $2^h$ times the optimum. For every
positive integer $h$, the minimum number of messages is the same whether
the encoder sees only $j$ or the full realization. We measure summary length and exclude the cost of acquiring
the data or computing the summary.
\end{abstract}


\section{One probability table, two budgets}\label{sec:1}

Two systems use the same table of legal task pairs at depth 48. In both,
the row function reports the high bit of the 24th base-four digit, and the
column function can inspect only positions 24 through 46. The row and
column outputs equal one with probabilities $1/2$ and $1/4$, respectively.
The event that the row output is zero and the column output is one has
probability $2^{-48}$. Call this the \emph{rare event}. These three probabilities
determine the joint law. The rare cells occupy exactly the same rows
and blocks in both systems. If we must retain at least half of each
output group, will 60 bits suffice to index the permits?

One system needs 50 bits and the other needs 68
(Section~\ref{sec:6.2}). The difference lies in the number of rare cells
in each block. A single permit can cover all the rare cells in a block,
but it cannot meet two blocks in the same layer. The more concentrated
the rare mass, the fewer blocks we need to retain half of it. A permit
serving the rare group can also cover cells in other groups. To turn a
block count into a budget for the entire cover, we must quantify this
overlap.

The designer knows the observation functions and can choose an optimal
cover for each system separately. The planner who reserves capacity may
know much less. How much can the optimal cost vary when the joint law
is fixed? What additional information lets the planner set a budget to
a given accuracy?

\subsection{Why use a layered relation?}\label{sec:1.1}

How many positions must the agents inspect to produce a rare event,
and how many permits do they need to retain a prescribed fraction of
the corresponding pairs? A two-state rule links the event's probability
to the size of the rectangles that can cover it. Initially the digits
at each position may agree or the column digit may advance one step
around a four-cycle. After the first advance, only the high bits of the
remaining digits must agree. A late first advance is rare and leaves
few low bits free to vary. Inspecting more column positions lets us
move the advance earlier and restrict other digits to preserve the
entire output law.

The argument has three parts.
\begin{enumerate}
\item On any finite relation, independent choice and quotas lead to a
partial cover by safe rectangles. Once the optimum for each realization
is known, cost prediction and safe capacity reservation both reduce to
problems about intervals on the real line.
\item On $H_m$, a safe rectangle meets at most one block of each flip layer.
Meeting a block constrains at least one side of the rectangle. In the rare-law construction of
Section~\ref{sec:4}, row quotas allow us to add just the blocks carrying
rare cells. For each column, the partners with the opposite high bit form a
separate group under column quotas. The cover must then meet every
block in the layer. This accounts for
the two slopes in Theorem~\ref{thm:1}.
\item When the blocks containing rare cells are fixed, we group blocks of
equal weight by their common partners. By dropping permits whose coverage
largely overlaps that of the new rectangles, we obtain the error bound in
Theorem~\ref{thm:2}. We then determine the exact bit width
(Corollary~\ref{cor:1}) and use the same crossing index $j$ to construct
optimal summaries for every positive integer overhead
(Section~\ref{sec:7.2}).
\end{enumerate}

\subsection{Related work}\label{sec:1.2}

\paragraph{Local observations.}
Noninteractive simulation asks whether two local functions of a correlated
source can produce a prescribed output law. See Yu and Tan~\cite{ref7}
for binary outputs and Yu, Anantharam, and Chen~\cite{ref8} for graphs
of joint types. For a finite-alphabet i.i.d.\ source with a fixed
single-letter law, suppose that each side applies a deterministic function
to one preselected position. Every positive output probability is then
bounded below by a positive constant independent of the string length.
If the two sides inspect the same position, the bound follows from the
single-letter joint law. If they inspect different positions, it follows
from the product of the marginals. Here each address is
uniform, but the sequence of digit pairs has memory. Once an output law
is fixed, we compare the covering costs induced by different realizations
of that law.

\paragraph{Rectangle covers.}
For a binary matrix, Lemmas 2.2 and 2.3 of Gregory et al.~\cite{ref2}
identify nonnegative integer rank with the biclique partition number
and Boolean rank with the biclique cover number, respectively. Their
Lemma 3.4 attributes the isolation set bound to Gregory and
Pullman~\cite{ref1}. We allow overlap and test quotas on the union. For
any fixed realization, the indicator matrix of the union is bounded
entrywise by the matrix of the legal relation. Conversely, a Boolean
factorization of any such indicator matrix satisfying the quotas gives
a safe cover. Hence our problem minimizes Boolean rank over subrelations
satisfying the quotas. Our restriction to maximal rectangles follows the approach
of B\v{e}lohl\'avek and Trne\v{c}ka~\cite{ref3} to Boolean matrix
approximation from below. Gregory et al.~\cite{ref2}
derive counting constraints on covers of regular bipartite graphs in
terms of biclique dimensions in equations (4.1) and (4.3)--(4.5).
Section~\ref{sec:3} counts all maximal rectangles of a specific relation.
Our estimates depend on which small rectangles the quota for the rare
group forces us to use and how much demand from other groups those
rectangles can also satisfy.

\paragraph{Quotas.}
Each of the group, row, and column rules partitions the legal cells.
Under the two-sided rule, the sets subject to quotas may overlap. Inamdar and
Varadarajan~\cite{ref4} study quotas on partitions. The truncated coverage
functions of Chekuri et al.~\cite{ref5} express overlapping quotas.
More explicitly, in FairSC-IF of Duppala et al.~\cite{ref6}, take the legal
cells as elements and the safe rectangles as candidate sets of unit cost.
Use the corresponding integer quotas as group demands and set all lower
bounds on individual coverage probabilities to zero. Every integral
solution in the support of a feasible distribution must satisfy all group
quotas. Its cost is at least the minimum number of permits, and a distribution
concentrated on an optimal cover attains that bound in expectation.
Appendix~\ref{sec:A.3} compares the integer optimum with the optimum
of the linear relaxation on the same instance.

\paragraph{Worst-case cost prediction.}
For a fixed message, the minimax absolute error is the radius of
information for the compatible costs
(Novak and Wo\'zniakowski~\cite[Theorem~4.2]{ref9}). With the full
realization available, fixed-length summaries correspond to metric
entropy of the cost set (Daubechies et al.~\cite[equations (13)--(14)]{ref10}).
With partial information, each data value determines the extreme costs
and hence an interval. Measuring distance to an interval by the distance
to its farther endpoint and giving all intervals unit weight yields a
special case of the one-dimensional $k$-center problem for
uncertain points studied by Hu and Zhang~\cite{ref11}. Section~\ref{sec:2.2}
gives an interval stabbing argument for a fixed radius. The rectangle
covering problem determines the endpoints and gaps in our cost sets.

\paragraph{Half-mass quantiles.}
Choose a cell uniformly from the rare group and record its block.
Under the minimum-support convention, $\log P$ is the smooth entropy
of order zero of this block distribution when half of the mass may be
discarded (Saito, Yagi, and Matsushima~\cite[extended version, Definition~6]{ref12}).
Before rounding, the crossing point is the horizontal coordinate at
which the Lorenz curve of the nonincreasing weights reaches half the
total mass (Bosyk et al.~\cite{ref13}).
We relate this statistic of a single group to the optimum for a cover
shared by all four groups, with bounds in both directions. \hyperref[thm:B]{Theorem~B}
in Appendix~\ref{sec:B} gives separate covering estimates for half-mass
quantiles of integer weights and shows how the number of small weights
affects prediction accuracy. The gap estimates and exact counts in the
appendices use bounds on gaps between Farey fractions~\cite{ref14} and
M\"obius inversion for counting primitive lattice points~\cite{ref15}.

\section{Legal pairs, observations, and capacity decisions}\label{sec:2}

\subsection{Rectangle covers with quotas}\label{sec:2.1}

All logarithms have base two except for $\ln$. Let $H\subseteq X\times Y$ be a
finite nonempty relation of legal pairs. Each permit specifies two nonempty
sets $U\subseteq X$ and $V\subseteq Y$. Since the agents choose independently,
a permit is safe if and only if $U\times V\subseteq H$. We call such a product
a \emph{safe rectangle}. Its row and column sets need not be contiguous.

A \emph{realization} $\omega=(f,g)$ consists of two local functions
$f:X\to\{0,1\}$ and $g:Y\to\{0,1\}$. For $(i,j)\in\{0,1\}^2$, put
\[
 Q_{ij}(\omega)=\{(x,y)\in H:f(x)=i,\ g(y)=j\}.
\]
Write $H_x$ for the full row of legal cells with first coordinate $x$,
and $H^y$ for the full column with second coordinate $y$. The table below defines
the family $\mathcal Q_d$ of sets subject to quotas. We consider all
output pairs $(i,j)$ and omit empty sets. Each quota is a fraction of
the original size of the corresponding set.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Quota rule $d$ & Sets that must each meet the quota\\
\midrule
Group $(\mathrm{grp})$ & $Q_{ij}$\\
Row $(\mathrm{row})$ & $Q_{ij}\cap H_x$ for every row $x$\\
Column $(\mathrm{col})$ & $Q_{ij}\cap H^y$ for every column $y$\\
Two-sided $(\mathrm{both})$ & All sets for the row and column rules together\\
\bottomrule
\end{tabular}
\end{center}

The discard tolerance $0\le\varepsilon<1$ is the maximum fraction we may
omit from each set. Coverage is measured on the union, so each cell counts
only once. Define
\begin{equation}\tag{1}\label{eq:1}
\begin{gathered}
 K_d(\omega)=\min\left\{k:\;
 \begin{array}{l}
 B_1,\ldots,B_k\text{ are safe rectangles},\\
 |Q\cap\bigcup_{i=1}^k B_i|\ge(1-\varepsilon)|Q|
 \quad\forall Q\in\mathcal Q_d(\omega)
 \end{array}\right\},\\[2pt]
 C_d(\omega)=\log K_d(\omega).
\end{gathered}
\end{equation}
Adding a safe permit or extending any rectangle to a maximal safe
rectangle cannot decrease coverage of any set. Duplicate rectangles
can be discarded. Thus some optimal cover uses only maximal rectangles.
Here \emph{maximal} refers to inclusion and \emph{maximum} to area.

The logarithmic cost $C_d$ is real. A fixed-length permit index takes
$\lceil C_d\rceil$ bits. The designer knows $\omega$ and optimizes the
cover for it. The planner knows public conditions specifying a nonempty
finite class $\mathfrak A$ of compatible realizations. Write
$\mathcal C_d(\mathfrak A)=\{C_d(\omega):\omega\in\mathfrak A\}$ for
its cost set. We impose no prior on $\mathfrak A$.

\subsection{Predicting a real cost and reserving an integer capacity}\label{sec:2.2}

Let $Z$ specify the data available to an encoder. The encoder sees
$Z(\omega)$ and sends a deterministic message $T(\omega)$, where
$T=e\circ Z$ takes at most $n$ values. When $Z=\mathrm{id}$, the encoder sees the
full realization. Starting in Section~\ref{sec:5}, $Z=P$ gives only
the minimum number of whole blocks containing at least half the rare
cells. With $Z=j$, the encoder sees only the first index at which the
partial sum of the suffix weights, sorted in nonincreasing order,
reaches or exceeds half the total.
Given the public conditions, the encoding rule, and the message, the
planner faces one of two decisions.
\begin{itemize}
\item Predict $C_d(\omega)$ under absolute loss.
\item Reserve an integer capacity $B(T(\omega))\ge K_d(\omega)$ for
every realization, minimizing the worst-case ratio
$B(T(\omega))/K_d(\omega)$.
\end{itemize}

The planner need neither recover the observation functions nor construct a
single cover that works for every realization. We exclude the costs of
computation, sampling, and access to $Z$. We count bits in the cost summary
separately from those in the permit index used at execution time.

\begin{proposition}[Equivalence of the two losses]\label{prop:1}
For fixed $d,\mathfrak A,Z$, define
\[
\begin{aligned}
 E_n^Z&=\min_{e,\widehat C}\max_{\omega\in\mathfrak A}
 |\widehat C(T(\omega))-C_d(\omega)|,\\
 \Gamma_n^Z&=\min_{e,B:\, B\circ T\ge K_d}\max_{\omega\in\mathfrak A}
 \frac{B(T(\omega))}{K_d(\omega)}.
\end{aligned}
\]
Both minimizations are over encodings with at most $n$ messages. Let $K_t^-,K_t^+$ be the smallest
and largest optimal permit counts among realizations sending message $t$.
We take extrema only over messages that actually occur. Then
\begin{equation}\tag{2}\label{eq:2}
 \boxed{\quad 2E_n^Z=\log\Gamma_n^Z
 =\min_{e:\,|\operatorname{im}T|\le n}
 \max_t\log\frac{K_t^+}{K_t^-}.\quad}
\end{equation}
\end{proposition}

\begin{proof}
Fix an encoding. For each message, any prediction incurs an error of at
least half the logarithmic range at one of the two endpoints. The midpoint
on the log scale attains that bound. The planner must reserve
at least $K_t^+$ permits. Reserving exactly this many gives a worst-case
ratio of $K_t^+/K_t^-$. Maximizing
over messages and minimizing over encodings proves the identity. The same
partition can optimize both losses.
\end{proof}

\paragraph{Summary length.}
For real $h\ge0$, put
\begin{equation}\tag{3}\label{eq:3}
 L_Z(h)=\min\{n:\Gamma_n^Z\le2^h\}
       =\min\{n:E_n^Z\le h/2\},\qquad
 I_Z(h)=\lceil\log L_Z(h)\rceil.
\end{equation}
Both are infinite if the target is unattainable. Here $L_Z$ counts
messages and $I_Z$ counts bits in one fixed-length summary. The capacity
overhead $h$ is measured in bits, $h/2$ is the corresponding symmetric
prediction tolerance, and $\varepsilon$ is the discard tolerance for
tasks. For a $b$-bit summary take $n=2^b$.

\paragraph{Full information.}
The number $L_{\mathrm{id}}(h)$ is exactly the minimum number of closed
intervals of length $h$ covering $\mathcal C_d$. Indeed, each message
spans a cost range of at most $h$. Conversely, assign points in overlapping
intervals to the first such interval in a fixed order. In particular,
$L_{\mathrm{id}}(0)$ is the number of distinct values of the optimal permit count.
Without information ($n=1$), the optimal prediction error is half the
cost range.

\paragraph{Access only to $Z$.}
Let $l_z,u_z$ be the extreme costs compatible with data value $z$.
If $u_z-l_z>h$ for some $z$, no number of messages suffices. Otherwise
$L_Z(h)$ is the minimum number of real points meeting all the intervals
\[
 [\,u_z-h/2,\ l_z+h/2\,].
\]
A point in several intervals serves as a common prediction for all of them. Repeatedly
choose the smallest right endpoint and remove all intervals containing it.
The intervals supplying these endpoints are pairwise disjoint, so every
solution needs at least as many points. This proves optimality.

\subsection{A layered source and three inspection models}\label{sec:2.3}

Fix an integer $m\ge1$ and let $M=2^m$. In $H_m$, both row and
column addresses are base-four strings of length $m$. Write $\mathrm{hi}(z)=\lfloor z/2\rfloor$
and $\ell(z)=z\bmod 2$ for the high and low bits of a digit $z$. Start
in state $\mathsf B$ and apply the following rule at each position.
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
State & Allowed column digit at position $i$ & Next state\\
\midrule
$\mathsf B$ & $y_i=x_i$ & $\mathsf B$\\
$\mathsf B$ & $y_i=x_i+1\bmod 4$ (an \emph{advance}) & $\mathsf A$\\
$\mathsf A$ & $\mathrm{hi}(y_i)=\mathrm{hi}(x_i)$, either low bit & $\mathsf A$\\
\bottomrule
\end{tabular}
\end{center}

Every legal joint prefix of length less than $m$ has eight one-step
extensions. Fixing either address leaves two choices at each position. Thus every row and every column has $M$
partners and there are $M^3$ legal cells. We use the uniform law on legal
cells throughout. Both marginals are uniform, and the eight extensions of
any joint history are equiprobable. Write $\sigma$ for the position of
the first advance, with $\sigma=\infty$ if the addresses agree throughout.
Even conditional on the entire column $y$,
\[
 \Pr(\sigma\ge a\mid Y=y)=2^{1-a},\qquad
 \Pr(\mathrm{hi}(X_a)\ne\mathrm{hi}(y_a)\mid Y=y)
 =2^{-a}\mathbf1_{\{\ell(y_a)=0\}} .
\]
For the first advance to occur at or after $a$, the addresses must agree
in their first $a-1$ digits. A change in the high bit at $a$ further
requires an advance from an odd digit to an even one. Thus a single observation
far along each address can detect a very rare joint event.

The row function inspects one base-four position of its choice.
We consider three models for the column budget $r$. In the first, the
column function depends on at most $r$ preselected positions. In the
second, a deterministic query tree of worst-case depth at most $r$
computes it. In the third, each positive input has a certificate of
width at most $r$. A positive certificate specifies enough digit values
to force output one. Its width is the number of positions specified.

A query tree can inspect preselected positions, and each path to a
positive leaf gives a certificate. A bound on positive certificate
width alone need not give the same bound on query depth. We optimize separately in each model.
The budget $r$ counts positions, $\lceil C_d\rceil$ counts bits in a
permit index, and $b$ counts bits in a summary.

Figure~\ref{fig:relation} illustrates how the first advance controls the
number of free choices left in a legal pair.

\begin{figure}[htbp]
\centering
\begingroup
\definecolor{firstflip}{rgb}{0.08,0.25,0.43}
\definecolor{secondflip}{rgb}{0.84,0.46,0.07}
\definecolor{noflip}{rgb}{0.78,0.83,0.86}
\definecolor{grid}{rgb}{0.45,0.49,0.52}
\setlength{\unitlength}{10pt}
\newcommand{\markcell}[3]{\put(#1,#2){\makebox(1,1){\color{#3}\rule{9pt}{9pt}}}}
\newcommand{\equalprefix}{%
 \markcell{0}{3}{noflip}\markcell{1}{3}{noflip}%
 \markcell{1}{2}{noflip}\markcell{2}{2}{secondflip}%
 \markcell{2}{1}{noflip}\markcell{3}{1}{noflip}%
 \markcell{3}{0}{noflip}\markcell{0}{0}{secondflip}}
\newcommand{\advanceprefix}[1]{%
 \markcell{0}{3}{#1}\markcell{1}{3}{#1}%
 \markcell{0}{2}{#1}\markcell{1}{2}{#1}%
 \markcell{2}{1}{#1}\markcell{3}{1}{#1}%
 \markcell{2}{0}{#1}\markcell{3}{0}{#1}}
\newcommand{\digitlabels}[1]{%
 \put(.5,16.75){\makebox(0,0){#10}}\put(1.5,16.75){\makebox(0,0){#11}}%
 \put(2.5,16.75){\makebox(0,0){#12}}\put(3.5,16.75){\makebox(0,0){#13}}}
\newcommand{\rowlabels}[1]{%
 \put(-.8,3.5){\makebox(0,0){#10}}\put(-.8,2.5){\makebox(0,0){#11}}%
 \put(-.8,1.5){\makebox(0,0){#12}}\put(-.8,.5){\makebox(0,0){#13}}}
\begin{minipage}[c]{.44\linewidth}
\centering
\begin{picture}(18,18)(-1.6,-.3)
\fontsize{7}{8}\selectfont\sffamily
\put(0,0){\digitlabels{0}}\put(4,0){\digitlabels{1}}
\put(8,0){\digitlabels{2}}\put(12,0){\digitlabels{3}}
\put(0,12){\rowlabels{0}}\put(0,8){\rowlabels{1}}
\put(0,4){\rowlabels{2}}\put(0,0){\rowlabels{3}}
\put(0,12){\equalprefix}\put(4,8){\equalprefix}
\put(8,4){\equalprefix}\put(12,0){\equalprefix}
\put(4,12){\advanceprefix{noflip}}\put(8,8){\advanceprefix{firstflip}}
\put(12,4){\advanceprefix{noflip}}\put(0,0){\advanceprefix{firstflip}}
\color{grid}\linethickness{.35pt}
\multiput(0,0)(0,4){5}{\line(1,0){16}}
\multiput(0,0)(4,0){5}{\line(0,1){16}}
\end{picture}
\end{minipage}\hfill
\begin{minipage}[c]{.52\linewidth}
\small\raggedright
{\color{firstflip}\rule{9pt}{9pt}}\quad\textbf{Flip at position 1}\\
The second digits need only agree in their high bits. Each block has
two rows and two columns.\par\medskip
{\color{secondflip}\rule{9pt}{9pt}}\quad\textbf{Flip at position 2}\\
The first digits agree. With no suffix left to choose, each block
consists of a single cell.\par\medskip
{\color{noflip}\rule{9pt}{9pt}}\quad\textbf{No flip}\\
The high bits agree at both positions. The low bits may differ.
\end{minipage}
\endgroup
\caption{The relation $H_2$ in lexicographic order. Rows are indexed by
$x$ and columns by $y$. The grid groups addresses by their first digit.
Each row and column has four legal cells. Blank cells are illegal.}
\label{fig:relation}
\end{figure}

\section{Which cells can one permit cover?}\label{sec:3}

For the cost bounds we need only area estimates and restrictions on
how rectangles meet the blocks in each layer. We also give a complete
classification of maximal rectangles. In this section $s,t$ denote
strings of low bits.
From Section~\ref{sec:4} onward, $s$ denotes the integer exponent
in the probability of the rare event.

\subsection{Lifting pairs of low bit strings to permutations of high bit strings}\label{sec:3.1}

Split each row digit into its high and low bits, writing $x_i=2u_i+s_i$.
Represent the row address by the pair of bit strings $(u,s)$ and the
column address analogously by $(v,t)$. Read the low bit strings as
integers, most significant bit first,
and let $e_j$ be the unit vector with a one in position $j$ from the left.
Define
\[
 \chi(s,t)=
 \begin{cases}
 0,&s\le t,\\
 e_i,&s>t,\quad i=\min\{j:s_j\ne t_j\}.
 \end{cases}
\]
A pair is legal if and only if $u\oplus v=\chi(s,t)$. Indeed, in a
legal pair the first advance occurs where the low bit strings first
differ. At that position, a change from $0$ to $1$ preserves the high
bit, whereas a change from $1$ to $0$ flips it. If the low bit strings
agree, the addresses must agree throughout. Conversely, the displayed
rule enforces equality before the first difference, an advance there,
and agreement of the high bits thereafter. Thus for each common high
bit string, the low bit strings form the half-graph $s\le t$. Each
remaining legal cell joins two high bit strings along a hypercube edge
in the coordinate where the low bit strings first differ.

\paragraph{At least one side has a fixed high bit string.}
In any fixed column, each row low bit string occurs at most once.
The same holds with rows and columns interchanged. Consider two rows
$(u,s),(u',s')$ of a safe rectangle with $u\ne u'$ and $s<s'$. For any
common column $(v,t)$,
\[
 0\ne\Delta=u\oplus u'=\chi(s,t)\oplus\chi(s',t).
\]
Hence $t<s'$. If $s\le t<s'$, then $\Delta$ has Hamming weight one and
$v=u$. If $t<s$, the flips must be distinct, so $\Delta$ has weight two.
In the latter case, let $i$ be the first position where $s,s'$ differ.
Then $t$ must agree with $s$ through position $i$.
An earlier difference would make the two
flips identical, and since $s_i=0$ and $s'_i=1$, the inequality $t<s$
forces $t_i=0$ once the earlier bits agree. Thus $v=u'\oplus e_i$.
The two cases are mutually exclusive for fixed $\Delta$, so all common
columns have the same high bit string. If no such pair of rows exists,
the row high bit string is fixed.

\subsection{Area, intersections with blocks, and a restriction on one side}\label{sec:3.2}

\begin{geometrylemma}
Every safe rectangle $X\times Y$ satisfies
\[
 |X|+|Y|\le M+1,\qquad |X|\,|Y|\le M^2/4+M/2.
\]
\end{geometrylemma}

\begin{proof}
Neither side repeats a low bit string. If the two sides shared two
low bit strings, the two diagonal pairs and the pair above the diagonal
would force all four high bit strings to agree. The pair below the
diagonal would require a flip. Hence the sides share at most one low bit
string. This gives the bound on the sum of the side lengths. The product
is largest when the two integer lengths are as close as possible, giving
the area bound.
\end{proof}

Let $W_i$ be the set of legal cells whose high bits differ at position $i$.
This can occur only at the first advance, with digits $1\to2$ or $3\to0$.
Fixing the preceding common prefix, the direction of the advance, and
the common high bit string thereafter partitions $W_i$ into
\[
 M_i=4^{i-1}\cdot2\cdot2^{m-i}=2^{m+i-1}
\]
disjoint blocks, each of side length $2^{m-i}$.

\emph{In each fixed flip layer $W_i$, a safe rectangle meets at most one
block. If it meets a block, either its entire row set lies in the row set
of that block or its entire column set lies in the column set of that
block.} Indeed, suppose all rows have high bit string $u$. Take a column
$(u\oplus e_i,t)$ of a cell in the intersection. Every row low bit string
must agree with $t$ in the first $i-1$ positions and have a one at
position $i$. Any other column meeting this layer in the rectangle must
have the same prefix and high bit string as the chosen column. These
data uniquely determine the block. If the column high bit string is
fixed, interchange the two sides and complement both low bit strings,
using $\chi(s,t)=\chi(M-1-t,M-1-s)$. Section~\ref{sec:3.1} shows that
these cases exhaust all rectangles.

\paragraph{A bound for general relations.}
Suppose $N$ rectangles suffice to meet the quotas of the ordinary groups.
Suppose also that one exceptional group lies in a collection of safe blocks
and every safe rectangle meets at most one of them. Let $P_\varepsilon$
be the minimum number of blocks needed to meet the exceptional quota.
To attain this minimum, order the blocks by the number of exceptional
cells they contain, largest first, and take just enough to meet the quota.
Suppose that at least $G$ cells must be covered in total, that every
rectangle has area at most $A_0$, and that every rectangle meeting the
exceptional group has area at most $A_1$. Then the minimum number of
permits needed to meet all quotas satisfies
\begin{equation}\tag{G}\label{eq:G}
 P_\varepsilon+\frac{[G-P_\varepsilon A_1]_+}{A_0}
 \ \le\ K\ \le\ N+P_\varepsilon,\qquad [z]_+=\max(z,0).
\end{equation}
For the lower bound, take any feasible cover and select $P_\varepsilon$
of its rectangles, each covering an exceptional cell in a different block.
Subtract their maximum possible contribution to the covered area before
counting the remaining rectangles. For the upper bound, add the blocks
selected in the above order to the cover of the ordinary groups.
In $H_m$, the restriction on one side improves the bound on $A_1$.
To exploit the contribution of the new rectangles to the ordinary
quotas in the upper bound, we must control their overlap with the
original rectangles. Section~\ref{sec:5} gives such a construction.

\subsection{Classification of maximal rectangles}\label{sec:3.3}

\begin{structuretheorem}
Each maximal safe rectangle contains a unique diagonal cell
$((u,\xi),(u,\xi))$. Let $j$ be the last flip layer met by the rectangle,
with $j=0$ if there is no flip. Each of the $M^2(m+1)$ possible labels
$((u,\xi),j)$ occurs exactly once. All maximal rectangles satisfy
\[
 |X|+|Y|=M+1.
\]
Write $a=|X|$ and $z=\min(a,M+1-a)$. The number of maximal rectangles
with exactly $a$ rows is
\[
 N_a=\frac{M^2}{2^{\lceil\log_2 z\rceil}}\qquad(1\le a\le M).
\]
Consequently, the maximum area is $M^2/4+M/2$, attained by $4M$
rectangles. Moreover, even after arbitrary independent permutations
of its rows and columns, the relation matrix cannot be written as a
Kronecker product of two nontrivial zero-one matrices.
\end{structuretheorem}

\paragraph{Full and partial covers.}
The diagonal cells form a fooling set of size $M^2$. If both cross pairs
of two distinct addresses were legal, their digits at the first difference
would each have to be the successor of the other modulo~$4$. This is
impossible, so any safe rectangle contains at most one diagonal cell.
One rectangle per row attains the resulting lower bound for full coverage,
giving $K_d=M^2$ when $\varepsilon=0$. The fooling set argument alone
neither ensures that every maximal rectangle contains a diagonal cell
nor forces any particular diagonal cell to be retained at positive
tolerance.

The proof of the structure theorem starts from Section~\ref{sec:3.1}. For a
fixed row high bit string, let $\xi$ be the largest row low bit string and
obtain $L$ by padding the longest common prefix of all row low bit strings with
zeros. Maximality forces the row low bit strings to fill $[L,\xi]$. We apply
the same argument to the other side by symmetry and remove duplicates for each
diagonal cell to obtain the stated counts. Appendix~\ref{sec:G} gives the full
proof and a counterexample for a modified flip rule. The cost bounds below use
only the geometric restrictions in Section~\ref{sec:3.2}.

\section{Cost sets and inspection thresholds under a fixed law}\label{sec:4}

Let $m\ge4$ and $1\le r\le m$ be integers, and let $0<\varepsilon\le1/2$.
The row function inspects one position. For the column function, we
consider each of the three models in Section~\ref{sec:2.3}. With rows
and columns indexed by outputs $0,1$ in that order, the joint laws are
\[
 \mu_U=\begin{pmatrix}1/4&1/4\\1/4&1/4\end{pmatrix},\qquad
 \mu_s=\begin{pmatrix}1/2-p&p\\1/4+p&1/4-p\end{pmatrix},
 \qquad p=2^{-s},\quad s\in\{4,\ldots,m\}.
\]
We call $Q_{01}$ the rare group and write $\mu_R=\mu_m$. We take
integer exponents to ensure that the exact laws are attainable at the
given depth. Each cell has probability $2^{-3m}$, so arbitrary real
exponents need not be feasible.

Write $\mathrm{grp},\mathrm{row},\mathrm{col},\mathrm{both}$ for group,
row, column, and two-sided quotas, respectively. Fix $m,\varepsilon,r,d$,
the inspection model, and the joint law $\mu$. Let $\mathcal C_d(\mu,r)$
be the set of costs of all compatible realizations.

\subsection{Statement and interpretation}\label{sec:4.1}

For nonempty compact sets $A,B\subset\mathbb R$, let $d_H(A,B)$ be the
smallest $\delta\ge0$ such that each set lies in the closed
$\delta$-neighborhood of the other. Denote the intervals in the table
below by $J_d(\mu,r)$.

\begin{theorem}[Cost separation under a common joint law]\label{thm:1}
Let $L=\log(1/\varepsilon)$, $B_0=m+\min\{m,L\}$, and $\Delta_0=2m-B_0$.
For both joint laws in the table, all four types of quotas, and each
inspection model,
\[
 d_H(\mathcal C_d(\mu,r),J_d(\mu,r))\le5.
\]
Thus every attainable cost lies within five bits of the interval, and
every point of the interval lies within five bits of an attainable cost.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Quotas & $\mu_U$ & $\mu_R$\\
\midrule
Group & $\{B_0\}$ & $[2m-\min(\Delta_0,4r),2m]$\\
Row & $[B_0,2m]$ & $[2m-\min(\Delta_0,4r),2m]$\\
Column or two-sided & $[B_0,2m]$ & $[2m-\min(\Delta_0,2r),2m]$\\
\bottomrule
\end{tabular}
\end{center}
For the endpoints given here, no smaller constant works uniformly.
For the full range of integer exponents $s$, take $c_d=4$ for group and
row quotas and $c_d=2$ for column and two-sided quotas. Define
$F_{d,s}(r)=\max(B_0,m+s-c_dr)$. Then
\begin{equation}\tag{T}\label{eq:T}
 \boxed{\quad F_{d,s}(r)-2\ \le\ \min\mathcal C_d(\mu_s,r)
 \ \le\ F_{d,s}(r)+\log 17.\quad}
\end{equation}
\end{theorem}

In particular, each law $\mu_s$ can be realized by inspecting one position
on each side. At fixed positive tolerance, the threshold column budget
for attaining cost $m+O_\varepsilon(1)$ is $s/4+O_\varepsilon(1)$ for
group or row quotas and $s/2+O_\varepsilon(1)$ for column or two-sided
quotas.
More precisely, $r\ge s/c_d-O_\varepsilon(1)$ is necessary, and
$r=\lceil s/c_d\rceil$ suffices. If $s=\lfloor\beta m\rfloor$ for fixed
$0<\beta\le1$, the two thresholds as $m$ grows are $\beta m/4$ and
$\beta m/2$, up to bounded terms.

For $s=m$, the length of the corresponding interval in the table differs
from the diameter of the cost set by at most ten bits. At fixed tolerance, once the
inspection budget reaches the indicated threshold, the cost range under
the rare law is $m+O_\varepsilon(1)$. For $s<m$, \eqref{eq:T} addresses
only the minimum. Indeed, under group quotas, each group has mass at
least $p$, so the truncated cover in the next subsection gives cost at
most $B_0+s+2$. Thus the right endpoint $2m$ in the table does not
extend to all $s$.

\subsection{A truncated cover and a common lower bound}\label{sec:4.2}

Throughout this subsection, $0<\varepsilon\le1/2$. For arbitrary
observations and all four types of quotas,
\[
 B_0-1\le C_d(f,g)\le2m.
\]
For the upper bound, use one permit per row. For the lower bound, let
$D_v$ be the set of legal cells in which the first $v$ digits agree, so that
$D_0=H_m$. Take
\[
 v=\min(m-1,\lfloor L\rfloor-1),\qquad d'=2^{m-v},\qquad
 t=\varepsilon2^v.
\]
A safe rectangle cannot meet $D_v$ at two different common prefixes.
Otherwise, advances in opposite directions would both have to be legal
at the first difference. After deleting the fixed prefix, the part of
the rectangle in $D_v$ lies in $H_{m-v}$, so its area is at most
$(d')^2/4+d'/2$ by Section~\ref{sec:3.2}. At most a fraction $\varepsilon$
of the whole table can be lost. Hence at least $(1-t)M^2d'$ cells of
$D_v$ must be retained. If $L<m$, then $d'\ge4$ and $1/4<t\le1/2$, so
\[
 K_d\ge(8/3)(1-t)M^2/d'=(8/3)t(1-t)2^{B_0}\ge2^{B_0-1}.
\]
If $L\ge m$, then $d'=2$ and $t\le1/2$, again giving $K_d\ge2^{B_0-1}$.

For $c\ge1$, we construct a cover $T_c$ that discards at most a fraction
$\varepsilon/c$ of each full row and column and uses at most
$4c\,2^{B_0}$ permits. Set $u=\min(m,\lceil L+\log c\rceil)$. If $u=m$,
use one permit per row to retain all cells. Otherwise discard only
$D_u$. In this latter case each row and column loses exactly a fraction
$2^{-u}$ of its partners. For each remaining cell with first
advance at $b\le u$, record the row prefix through position $b$ and
the common high bit string thereafter. These data determine the column
prefix, and both sides can choose the remaining low bits freely.
The number of permits is
\[
 \sum_{b=1}^u4^b2^{m-b}=2^{m+1}(2^u-1).
\]
When $u<m$, substituting $u$ gives the claimed upper bound. When $u=m$,
we have $L+\log c>m-1$, so $4^m\le4c\,2^{B_0}$.

This construction also separates the ordinary groups from an exceptional
one. Under group quotas, suppose every group except one has mass at least
$\gamma$. Then $T_{1/\gamma}$ suffices for all ordinary groups. Even
if all losses fall in a single ordinary group, they account for at most
a fraction $\varepsilon$ of that group. If the exceptional group lies
in one flip layer $W_a$, combining this observation with~\eqref{eq:G}
gives
\[
 \max(2^{B_0-1},P_\varepsilon)\le K_{\mathrm{grp}}
 \le (4/\gamma)2^{B_0}+P_\varepsilon.
\]
If all groups have mass at least $\gamma$, take $P_\varepsilon=0$.
Section~\ref{sec:5} refines this estimate by accounting for permits that
serve both ordinary and exceptional groups.

\subsection{Varying the observed position under the uniform law}\label{sec:4.3}

For $1\le j\le m$, define three pairs of local observations by
\[
 P_j=(\ell(x_j),\ell(y_j)),\qquad
 Q_j=(\ell(x_j),\mathrm{hi}(y_j)),\qquad
 Q'_j=(\mathrm{hi}(x_j),\ell(y_j)).
\]
Given any legal joint history through position $j-1$, the eight legal
digit pairs at position $j$ are equiprobable. Each row and column of
the local table has one odd and one even option. Under each of the
three observation pairs, every output pair therefore occurs in two
cells. Thus the conditional output law is $\mu_U$ for every history.

\paragraph{Group quotas.}
Under the uniform output law, even if all cells discarded by $T_4$
belong to a single group, they account for at most a fraction
$\varepsilon$ of that group. By Section~\ref{sec:4.2}, all compatible costs lie in
$[B_0-1,B_0+4]$. The observations $P_j$ ensure that this set of costs
is nonempty, so its Hausdorff distance from $\{B_0\}$ is at most four.

\paragraph{Row or two-sided quotas.}
Fix a full address on one side and a compatible history up to the
preceding position. The two possible next digits on the other side
admit the same number of continuations. Under $P_j$, the two nonempty
groups in each full row or column therefore have equal size, so $T_2$
suffices. Now use $Q_j$. Whenever $x_j$ is odd, the partners whose high bit at position
$j$ differs from that of the row are precisely the columns of the
corresponding block of $W_j$. Row quotas thus force a cover to meet
every block in this layer. Use $M_j$ permits to cover these blocks in full and add
$T_2$. Each remaining nonempty row group occupies at least half its row,
and each nonempty column group occupies half its column. Thus
\begin{equation}\tag{U1}\label{eq:U1}
 M_j\le K_{\mathrm{row}}(Q_j)\le K_{\mathrm{both}}(Q_j)
 \le M_j+8\cdot2^{B_0}.
\end{equation}

\paragraph{Column quotas.}
Under $Q'_j$, fix a column whose digit at $j$ is even. Its row partners
in $W_j$ form exactly one of its conditional groups. Each remaining
nonempty column group occupies at least half the column. Thus the lower
and upper bounds in~\eqref{eq:U1} also hold for $K_{\mathrm{col}}(Q'_j)$.
The argument does not assume that interchanging rows and columns
preserves the original table.

For any of the three quota rules that check individual rows or columns
and any target $y\in[B_0,2m]$, set $j=\lfloor y-m\rfloor$. This is a
valid position since $B_0\ge m+1$. The corresponding observations give
\[
 y-2<C_d\le y+\log(8+1/2).
\]
Conversely, Section~\ref{sec:4.2} puts the cost of every observation
pair within one bit of the interval. This proves the uniform case.

\subsection{Lower bounds under the rare law}\label{sec:4.4}

Why does each additional column position reduce the budget-dependent
term in the lower bound by four bits in one case and two in the other?
We start with a positive certificate for a column containing a rare
cell. We then identify the
possible flip layer and compare what group and column quotas require
in that layer.

The columns that agree with the digits specified by a positive certificate
form a cylinder. We require only that every column with output one have
a certificate of width at most $r$. These cylinders may overlap.

Since the row output is balanced, the row function must have the form
$f(x)=\mathbf 1_{\{x_a\in S_1\}}$ for a two-element set $S_1$ of digits.
Let $\alpha_b$ and $\beta_b$ count the row digits outside $S_1$ that pair
legally with column digit $b$ under the rules for $\mathsf A$ and
$\mathsf B$, respectively. Given a full column $y$, the probability of
still being in $\mathsf B$ at position $a$ is $2^{1-a}$. At each earlier
position exactly one option gives equality, and all options admit the
same number of continuations. Hence
\begin{equation}\tag{U2}\label{eq:U2}
 \Pr(f=0\mid Y=y)
 =(1-2^{1-a})\frac{\alpha_{y_a}}{2}
 +2^{1-a}\frac{\beta_{y_a}}{2}.
\end{equation}
Consider a positive certificate of width at most $r$ whose cylinder
contributes positive mass to $(f,g)=(0,1)$. Under the uniform column
marginal, the cylinder has probability at least $4^{-r}$.

\paragraph{Case 1.}
If the cylinder leaves position $a$ free, the average of~\eqref{eq:U2}
over the cylinder is $1/2$. If $a=1$ and the cylinder fixes this position,
a positive conditional probability is at least $1/2$. If $a\ge2$ and the
cylinder fixes digit $b$ at this position with $\alpha_b>0$, the
conditional probability is at least $1/4$. In any of these cases,
$2^{-s}\ge4^{-r}/4$, or $2r\ge s-2$. Then
$m+s-c_dr\le m+2\le B_0+1$, so the common lower bound already gives
$C_d\ge F_{d,s}(r)-2$.

\paragraph{Case 2.}
If no contributing cylinder falls under Case~1, every contributing
cylinder fixes position $a\ge2$ to a digit $b$ with $\alpha_b=0$ and
$\beta_b>0$. It follows that $S_1$ consists of the two digits sharing
the high bit of $b$, that $b$ is even, and that $\beta_b=1$.
Thus~\eqref{eq:U2} equals $2^{-a}$.
A single cylinder yields $2^{-s}\ge4^{-r}2^{-a}$, or $a\ge s-2r$.
Every rare cell lies in $W_a$.

There are $2^{3m-s}$ rare cells, and each rectangle covers at most
$4^{m-a}$ of them. For group and row quotas, retaining even half of
them requires
\[
 C_d\ge m-s+2a-1\ge m+s-4r-1.
\]
Under column quotas, every column with partners of the opposite high
bit at $a$ must retain a positive fraction of those partners. This
applies even to columns with output zero. Hence the cover must meet
every block in both flip directions. For column and two-sided quotas,
this gives
\[
 C_d\ge\log M_a=m+a-1\ge m+s-2r-1.
\]
Together with the common bounds, the two cases give
$F_{d,s}(r)-2\le C_d\le2m$. The argument never adds the probabilities
of different certificate cylinders, which may overlap.

\subsection{Preserving the joint law and approximating the interval}\label{sec:4.5}

Take $1\le q\le q_*=\min\{r,\lfloor(s-2)/2\rfloor\}$ and set
$a=s-2q\ge2$. Let $J$ consist of the first $q-1$ positions from the left
after omitting $a$, and let $E=\{y_i=0\text{ for all }i\in J\}$. Take
\[
 f_q(x)=\mathrm{hi}(x_a),\qquad
 g_q(y)=\mathbf 1_{\{y_a=2,\ E\}\,\cup\,\{y_a=3,\ E^c\}}.
\]
For $q=1$, $E$ always holds and only position $a$ is used. Each further
column inspection moves $a$ two positions to the left. The probability
of $E$ falls by a factor of four, while the probability of a flip at $a$
given $y_a=2$ rises by exactly the same factor.

By uniformity of the columns, $\Pr(g_q=1)=1/4$. By~\eqref{eq:U2},
given any full column with $y_a=2$, the row output is zero with probability
$2^{-a}$. If $y_a=3$, the row output is always one. Hence
\[
 \Pr(f_q=0,g_q=1)=4^{-q}2^{-a}=2^{-s}.
\]
Together with the row marginal, this gives $\mu_s$. These functions use
preselected positions and are therefore admissible in the other two models
as well.

\paragraph{Additional permits for row quotas.}
Start with $T_4$. In each full row, the transition to $\mathsf A$
occurs before position $a$ for at least half the partners. If the row
output is zero, all these partners have column output zero. If the row
output is one, interchanging the values $y_a=2,3$ among these partners
preserves legality and the truth value of $E$ while reversing the column
output. Thus each nonempty row
group outside the rare group occupies at least $1/4$ of its row, and
$T_4$ suffices for all of them.

Rare cells have a $1\to2$ advance at $a$. The event $E$ fixes
$\min(q-1,a-1)$ positions of the preceding common prefix. Take all
choices for the rest of that prefix and all common high bit strings
after the advance, retaining the corresponding blocks in full. Even if
$E$ also restricts the suffix, covering each entire block is safe.
The number of additional permits is
\[
 4^{(a-q)_+}2^{m-a}\le 2^{F_{\mathrm{row},s}(q)}.
\]
Indeed, the logarithm of the left side is $m+s-4q$ when $a\ge q$ and
only $m-a$ when $a<q$. Row quotas also imply group quotas.

\paragraph{Additional permits for column quotas.}
In each full column, the transition occurs before position $a$ for at least
half the partners, all with row output $\mathrm{hi}(y_a)$. Any partners
with the opposite output lie in $W_a$. Adding all of $W_a$ to $T_4$
therefore meets both column and row quotas, using
$M_a=2^{m+s-2q-1}$ additional permits.

Write $z_{d,q}=C_d(f_q,g_q)$. Apply the bounds from Section~\ref{sec:4.4}.
For group or row quotas we bound the number of rare cells per rectangle.
For column or two-sided quotas we count the blocks that the cover must
meet. This gives
\begin{equation}\tag{U3}\label{eq:U3}
 m+s-c_dq-1\le z_{d,q}\le F_{d,s}(q)+\log 17.
\end{equation}
The lower bound follows from the actual flip layer of the construction
whether or not the inspection budget is exhausted. For the upper bound,
$T_4$ uses at most $16\cdot2^{B_0}$ permits, and at most
$2^{F_{d,s}(q)}$ more suffice. Take $q=q_*$. If $q_*=r$, this proves
the upper bound in~\eqref{eq:T} directly. If $q_*<r$, then $a=2$ or $3$.
The cutoff of $T_4$ is at least three, so the cover already includes the
whole layer. No additional blocks are needed, and the cost is at most
$B_0+4$.

\paragraph{Approximating the whole interval.}
Now let $s=m$ and abbreviate $F_d=F_{d,m}$. Fix any
$y\in[F_d(r),2m]$. If some $1\le q\le q_*$ satisfies $F_d(q)\le y$,
choose the smallest such $q$. Then $2m-c_d(q-1)\ge y$, including when
$q=1$. By~\eqref{eq:U3},
\[
 y-c_d-1\le z_{d,q}\le y+\log 17.
\]
If no such $q$ exists, then $q_*<r$. Take $q=q_*$. The truncation
argument above gives $z_{d,q}\le B_0+4\le y+4$. Since
$F_d(q)>y\ge B_0$, \eqref{eq:U3} gives $z_{d,q}>y-1$.

Thus every point of the interval lies within five bits of an actual cost.
Conversely, Section~\ref{sec:4.4} puts every actual cost within two bits
of the interval. Together with Section~\ref{sec:4.3}, this proves the
distance bound in Theorem~\ref{thm:1}.

\paragraph{Average number of inspections.}
A query tree can inspect the designated column digit and test $E$,
stopping the test at the first nonzero digit. The expected number of
positions inspected is then at most
$1+\sum_{i=0}^{q-2}4^{-i}\le7/3$. The linear thresholds apply to the
number of preselected positions, worst-case query depth, or positive
certificate width. They give no such threshold for the average number
of queries.

\subsection{Sharpness of the constant five for the stated intervals}\label{sec:4.6}

Under $\mu_R$, take $r=1$ and $m\ge5$. For any fixed quota rule and
tolerance, all compatible realizations have the same optimal cost.
For group quotas and $\varepsilon=1/2$, this unique cost $C$ satisfies
\begin{equation}\tag{U4}\label{eq:U4}
 2m-5\le C\le 2m-5+\log(1+960\cdot2^{-m}).
\end{equation}

\begin{proof}
The column output is one with probability $1/4$. For any column with
output one, choose a positive certificate of width at most one. Its
cylinder already contains at least $1/4$ of all columns, so the entire
positive event is a cylinder fixing a single digit. Since
\[
 0<\Pr(f=0\mid g=1)=2^{2-m}<1/4,
\]
Case~1 of Section~\ref{sec:4.4} is excluded. The cylinder must fix
position $a$ to the even digit in the high bit class $S_1$, and
$2^{-a}=2^{2-m}$ gives $a=m-2$. The only two choices are interchanged
by adding $2$ modulo~$4$ at position $a$ on both sides. This permutation
preserves legal pairs in both states $\mathsf A,\mathsf B$, the state
transitions, and all four types of quotas. The optimal costs therefore
coincide.

The rare group consists of $4^{a-1}2^{m-a}=2^{2m-4}$ blocks of size
$4\times4$, all with the same flip direction. By Section~\ref{sec:3.2},
the number of permits must be at least half the number of blocks.
Covering any half of the blocks in full meets the rare group's quota.
In addition, truncate at $u=4$ as in
Section~\ref{sec:4.2}, using $30\cdot2^m$ permits and losing at most
$1/16$ of the whole table. Each of the other three groups occupies at
least $1/8$ of the table, so at least half of each is retained. Taking
logarithms gives~\eqref{eq:U4}.
\end{proof}

Here $J_{\mathrm{grp}}(\mu_R,1)=[2m-4,2m]$. The distance from its right
endpoint to the unique cost tends to five. Thus five is the smallest
uniform error constant \emph{for the interval formulas in
Section~\ref{sec:4.1}}. The argument leaves open the best constant
when the endpoints may change.

In this example, the joint law and inspection budget determine the
optimal cost uniquely, so the actual uncertainty is zero. The five bits
measure how closely the explicit interval approximates the entire cost
set. They do not measure the error in predicting the cost of a particular
realization from the joint law alone.

\subsection{Tolerance to perturbations of the joint law}\label{sec:4.7}

\begin{proposition}[Total variation threshold with fixed marginals]\label{prop:2}
Fix the row and column probabilities of output one at $1/2$ and $1/4$,
respectively. Let $\mathcal C_d^{(\delta)}$ be the union of the costs of
all compatible realizations with joint laws at total variation distance
at most $\delta$ from $\mu_R$. If $0\le\delta<2/M$, then
\[
 d_H\!\left(\mathcal C_d^{(\delta)},J_d(\mu_R,r)\right)\le5.
\]
At $\delta=2/M$, a realization of cost at most $B_0+3$ under all four
quota rules exists even for $r=1$. For this inspection budget
and fixed positive tolerance, the Hausdorff distance between the original
interval and the cost set grows without bound as $m$ increases.
\end{proposition}

\begin{proof}
Write $p'$ for the actual probability of the rare event. With both marginals fixed,
each of the four entries changes by $|p'-1/M|$ in absolute value, so
the total variation distance is $2|p'-1/M|$. Below the threshold,
$0<p'<2/M$. Realizations of the law at the center of the ball still
approximate every point of the interval. It remains to bound the
minimum cost of the additional realizations.

Use the two cases of Section~\ref{sec:4.4}. If some contributing cylinder
has average conditional probability at least $1/4$, then
$4^{-r}/4\le p'<2^{1-m}$, so integrality gives $2r\ge m-2$.
Otherwise $4^{-r}2^{-a}\le p'<2^{1-m}$, hence $a\ge m-2r$, and column
quotas still require the cover to meet every block of this layer.
Under group and row quotas the number of rare cells is now $p'M^3$.
The lower bound from the same certificate cylinder gives
\[
 K_d\ge\frac{p'M^3}{2\cdot4^{m-a}}
 \ge 2^{m+a-2r-1}\ge 2^{2m-4r-1}.
\]
Combining these estimates with the common bounds again gives
$F_{d,m}(r)-2\le C_d\le2m$.

At the threshold, take $f=\mathrm{hi}(x_1)$ and
$g=\mathbf1_{\{y_1=3\}}$, giving $p'=0$. By the convention in
Section~\ref{sec:2.1}, empty groups have no quota. Every nonempty
conditional group occupies at least half its row or column, so $T_2$
suffices. Meanwhile, the realization of the exact law with $q=1$ in
Section~\ref{sec:4.5} still belongs to the ball and has cost at least
$2m-5$.
\end{proof}

\paragraph{A gap at the threshold.}
When $m\ge6$, $r=1$, and $\delta=2/M$, both group and row quotas give
\[
 \mathcal C_d^{(\delta)}\subset [B_0-1,B_0+3]\ \cup\ [2m-6,2m].
\]
Each interval contains an attainable cost. The cylinder of a single
positive certificate contains $1/4$ of all columns, exactly the
fraction with output one. Thus the positive event is a cylinder
fixing one digit.
If $p'>0$, then $4p'\le8/M<1/4$, and~\eqref{eq:U2} gives
$p'=2^{-a}/4$ and $a\ge m-3$. The area bound for one block gives
$C_d\ge m+a-3$. If $p'=0$, the row observation must inspect the same
position. In every state possible at that position, the two row digits
that can pair with the specified column digit are exactly those giving
row output one. Thus, given a full row, the probability of column
output one is either zero or $1/2$, so $T_2$ suffices. At fixed positive tolerance, the gap
between the intervals grows linearly with depth.

Proposition~\ref{prop:2} concerns the union over realizations in the
neighborhood. It neither guarantees that every probability table there
is realizable nor supplies a method for estimating the probability of the
rare event from finite samples.

\subsection{Why the row function inspects only one position}\label{sec:4.8}

If the row function inspects just one position and has a balanced
output, exactly two digits at that position give output one.
Section~\ref{sec:4.4} uses this fact to confine all rare cells in Case~2
to one layer. This step can fail with two positions.

Take $m\ge5$, $a=m-3$, $b=m-2$, and set
\[
 f=\mathrm{hi}(x_a)\oplus\mathrm{hi}(x_b),\qquad
 g=\mathbf1_{\{(y_a,y_b)\in\{(2,1),(3,0),(1,2),(3,1)\}\}}.
\]
The marginals remain $1/2$ and $1/4$. For each listed pair of column
digits, the exclusive OR of the high bits is one. For such a pair,
the row output is zero precisely when a flip occurs at one of these
two positions. By Section~\ref{sec:2.3}, the conditional probabilities
of row output zero for the four pairs, in the order listed, are
$2^{-a},2^{-b},2^{-b},0$. Each pair has column probability $1/16$,
so the probability of the rare event is $(2^{-a}+2\cdot2^{-b})/16=2^{-m}$.
Half the rare cells lie in $W_a$ and half in $W_b$. This example
delineates the scope of the single-layer argument. The optimal thresholds
when both sides can inspect multiple positions remain open.

\subsection{From cost intervals to message counts}\label{sec:4.9}

Return to the two joint laws in the table in Section~\ref{sec:4.1}.
Let $W$ be the length of the corresponding interval $J=J_d(\mu,r)$.
For every message count $n\ge1$ and every $h>0$,
\begin{equation}\tag{4}\label{eq:4}
 \boxed{\left|E_n^{\mathrm{id}}-\frac{W}{2n}\right|\le5,\qquad
 \left|\log\Gamma_n^{\mathrm{id}}-\frac{W}{n}\right|\le10.}
\end{equation}
\begin{equation}\tag{5}\label{eq:5}
 \max\left(1,\left\lceil\frac{W}{h+10}\right\rceil\right)
 \le L_{\mathrm{id}}(h)
 \le\max\left(1,\left\lceil\frac{W+10}{h}\right\rceil\right).
\end{equation}

For any choice of at most $n$ prediction points, the distance to the
nearest point is a $1$-Lipschitz function. Its maxima on two sets at
Hausdorff distance at most five differ by at most five. This remains
true after optimizing over the prediction points. The optimal radius
for a closed interval of length $W$ is $W/(2n)$. Equal subdivision
gives the upper bound, and comparing the total length of the covering
intervals with the length to be covered gives the lower bound.
Proposition~\ref{prop:1} now gives~\eqref{eq:4}. If $N$ intervals of
length $h$ cover the actual cost set, extending each by five at both
ends covers $J$. Conversely, it suffices to cover the interval obtained
by extending $J$ by five at both ends. This proves~\eqref{eq:5}.

In particular, for fixed $h>0$ we have
$I_{\mathrm{id}}(h)=\log(1+W)+O_h(1)$. For very small $h$, these bounds
do not determine the exact integer. Column quotas admit a further
simplification. Once the column is fixed, the column output is constant,
so the groups to be checked depend only on the row function. The budget
planner therefore needs to know only which class in a suitable partition
contains the row function.

For~\eqref{eq:6} alone, fix $\varepsilon=1/2$ and let $h\ge2$ be an
integer. Under the uniform law take $m\ge4$ and any $r$. Under the rare
law assume $m\ge5$ and $2r\le m-2$. For column quotas, each of the three
inspection models gives
\begin{equation}\tag{6}\label{eq:6}
 \boxed{
 L_{\mathrm{id}}^{\mathrm{col}}(h)=
 \begin{cases}
 \lceil m/(h+1)\rceil,&\mu_U,\\
 \lceil(2r-1)/(h+1)\rceil,&\mu_R.
 \end{cases}}
\end{equation}
An encoder that sees only the row function $f$ can attain both optima.
When the row function groups digits by their high bit at position $a\ge2$,
$M_a+M/2\le K_{\mathrm{col}}\le M_a+2M$. Any $h+1$ consecutive such
positions can share one message, whereas positions at distance $h+1$
or more cannot. The proof in Appendix~\ref{sec:D.1} uses the number
of flip blocks, additive bounds on the remaining permits under column
quotas, and exact constructions for the compatible positions.
Equation~\eqref{eq:6} does not cover two-sided quotas or larger inspection
budgets under the rare law.

\section{How block weights affect the cost of a shared cover}\label{sec:5}

In Section~\ref{sec:4}, the positions inspected could vary across
realizations. We now fix the row function, the positions available to
the column function, and even the rows and blocks that contain rare
cells. We identify what can still vary and estimate how this variation
affects the cost of a single cover serving all four groups.

\subsection{From rare rows to realizable weights}\label{sec:5.1}

Let $k$ be a positive integer, $m=4k\ge12$, $a=m/2$, $\varepsilon=1/2$ and
$r=a-1$. Take the joint law to be $\mu_R$. Put $D_f=2^{a-2}$ and $S=D_f/4$. Fix
the row function $f=\mathrm{hi}(x_a)$ and allow the column function to inspect
positions $a,\ldots,m-2$. At the available positions after $a$, read the high
and low bit strings as integers $U$ and $V$, respectively, most significant bit
first. Write $U_x,V_x$ for the corresponding row values. Set $w=2^a=\sqrt
M=16S$.

A cell is \emph{rare} if its output is $(0,1)$. A row is \emph{rare}
if it contains a rare cell. We call a block containing a rare cell a
\emph{touched block}. In both classes below we fix the \emph{set of
rare rows} to be
\[
 \{x:x_a=1,\ U_x<S\}.
\]
We ask two questions. How much can the cost vary if we know the smallest
positive group proportions, including those within individual rows and
columns? Does knowing which suffix label minimizes the proportion
of rare partners among rare rows improve prediction at finer scales?

\begin{itemize}
\item In the \emph{broad class} $\mathcal F$, the column function may vary
subject only to the joint law, the restriction on inspected positions,
and the specified set of rare rows.
\item In the \emph{narrow class} $\mathcal F_*$, we specify two further pieces
of information. First, the minimum positive proportions for group, row, column
and two-sided quotas, in that order, are
\[
 (1/M,4/M,2^{-a},4/M).
\]
For group quotas the denominator is the number of legal cells in the full table.
For row and column quotas it is the number in the corresponding full row or
column. For two-sided quotas we take the smaller of the row and column minima.
Second, among the rare rows, the proportion of rare partners is smallest
precisely on those with $U_x=0$.
\end{itemize}

The first condition gives the minimum over nonempty groups for each
quota rule. The second compares only rare rows and specifies where the
minimum occurs, leaving its value unspecified.

Suppose some column with $y_a\in\{0,1\}$ has $g(y)=1$. The columns agreeing
with it at all available positions make up at least a fraction $4^{-(a-1)}=4/M$
of all columns and have the same output. On these columns the conditional
probability of $f=0$ is at least $1/2$, contradicting the prescribed
probability $1/M$ of the rare event. Thus a column can have output one only if
$y_a=2$ or $y_a=3$. By~\eqref{eq:U2}, the conditional probability of $f=0$
given a full column is $2^{-a}$ in the first case and $0$ in the second.

Write the column function in terms of the observed triple $(y_a,U,V)$
and set $n_\lambda=\#\{v:g(2,\lambda,v)=1\}$. Rare cells occur only in the $1\to2$
blocks at position $a$. A row with $x_a=1$ and $U_x=\lambda$ has exactly
$4n_\lambda$ rare partners, since the last two low bits of the column are free.
Thus $n_\lambda$ is positive precisely for $0\le\lambda<S$, and
\[
 \sum_{\lambda<S}n_\lambda
 =4D_f^2\Pr(g=1,y_a=2)=4D_f^2\,2^{-a}=4S.
\]
Each $\lambda<S$ corresponds to $4^{a-1}\cdot4=M$ blocks, each with $w$ rows and
$4n_\lambda$ rare columns. The total number of rare cells for this label is $4wM
n_\lambda$. All realizations in both classes have the same $MS$ touched blocks.

\begin{weightlemma}
Map each realization to $(n_0,\ldots,n_{S-1})$. The image of $\mathcal F$
consists of all positive integer vectors with sum $4S$. The image of $\mathcal
F_*$ consists of all such vectors satisfying $n_0<n_\lambda$ for
$1\le\lambda<S$.
\end{weightlemma}

\begin{proof}
Necessity follows from the count of rare partners. For sufficiency, we construct a
realization for each vector and verify the conditions of the corresponding class. Here
we must distinguish the minimum positive proportion over all row groups from the
minimum proportion of rare partners among rare rows.

For $0\le\lambda<S$, choose sets $E_\lambda\subseteq\{0,\ldots,D_f-1\}$ of sizes
$n_\lambda$ so that just one of them, $E_{\lambda_*}$, contains $0$. This is
possible since $n_\lambda\le3S+1<D_f$. Set
\[
 g=1\quad\Longleftrightarrow\quad
 (y_a=2,\ U<S,\ V\in E_U)\quad\text{or}\quad(y_a=3,\ U\ne S).
\]
The first branch accepts $D_f$ suffixes, and the second accepts all but
$D_f$ of the $D_f^2$ possible suffixes. This gives the required column marginal and a
rare event of probability
$2^{-a}/(4D_f)=1/M$. At $(2,\lambda_*,0)$, flipping the high bit of any
available suffix digit changes the output, as does changing the first available
digit to $0$. Any deterministic query tree must therefore inspect all
$a-1$ available positions on this input.

Since the last two positions are uninspected, the size of each nonempty group
within a row is a multiple of $4$. Take a row with $x_a=3$, $U_x=S$ and $V_x=1$. If the
first advance occurs before $a$, the column has $U=S$ and neither branch outputs
one. If the first advance occurs at $a$, then $y_a=0$. If the two addresses
agree through position $a$, an output of one requires a high-bit flip in the
inspected suffix. Only the last row digit of this suffix is odd, so the first
advance must occur there. Exactly four extensions are possible. The minimum
positive proportion over all row groups is therefore $4/M$. On the column side,
$\mathrm{hi}(x_a)$ gives a minimum positive proportion of $2^{-a}$. The
corresponding minima for group and two-sided quotas are $1/M$ and $4/M$,
respectively. Thus whenever the entry at label $0$ is the unique minimum, the
construction satisfies all the additional conditions of $\mathcal F_*$, even for
$n_0=2$ or $3$.
\end{proof}

\paragraph{The role of a lower bound on the weights.}
In $\mathcal F_*$ every label other than $0$ has weight at least $2$, so each of
its blocks contains at least eight rare columns. More generally, for a fixed
integer $k_0\ge0$, let $\mathcal F_{\le k_0}$ consist of the realizations in
$\mathcal F$ with at most $k_0$ labels of weight $1$. Then $\mathcal
F_*\subsetneq\mathcal F_{\le1}$. For example, the all-$4$ vector is realizable
in $\mathcal F_{\le1}$ and has no unique minimum. Section~\ref{sec:7.2} explains
why these restrictions yield the same asymptotic error coefficient. We continue
to reserve the terms broad and narrow classes for $\mathcal F$ and $\mathcal
F_*$, respectively.

\paragraph{Geometric quantities.}
Sort the positive weights $n_\lambda$ in nonincreasing order to obtain
$a_1,\ldots,a_S$. The
\emph{crossing index} $j$ is the first index at which the partial sum reaches or
exceeds $2S$. Define the \emph{fractional crossing point} $u$, the
\emph{half-mass block count} $P$ and the coefficient $c$ by
\[
 u=j-1+\frac{2S-\sum_{i<j}a_i}{a_j},\qquad
 P=\lceil Mu\rceil,\qquad c=(1-2/w)^2.
\]
Repeat each weight $M$ times and take entries in nonincreasing order until their
sum reaches or exceeds $2SM$. The number of entries taken is $P$. It is exactly the
minimum number of whole blocks needed to retain at least half the rare
cells. Its computation uses only the rare group.

\paragraph{What the two conditions reveal.}
The column function constructed above realizes the four specified minimum
positive proportions for every admissible positive integer weight vector. Fixing
these four values alone therefore leaves the set of realizable $u$ unchanged.
Specifying where the rare-row minimum occurs makes $n_0$ the unique minimum. This restriction leaves the leading term of the cost diameter under
group quotas unchanged.
Section~\ref{sec:7} examines its effect on prediction at finer scales.

\subsection{From a statistic of one group to the optimum for all four}\label{sec:5.2}

\begin{theorem}[Cost separation and recovery from the block count]\label{thm:2}
The following conclusions hold separately in each of the two classes above.

\smallskip
\noindent\textup{(i) \textbf{Cost variation for a fixed set of touched blocks.}}
Under group quotas the set of costs has Hausdorff distance at most $\log 3$ from
$[m,3m/2-5]$ and diameter $m/2+O(1)$. The cost diameter is $O(1)$ under row or
two-sided quotas and exactly zero under column quotas.

\smallskip
\noindent\textup{(ii) \textbf{Accuracy of prediction from the block count.}}
For this part take group quotas and write $K=K_{\mathrm{grp}}$, $C=\log K$ and
$Y=m+\log(2+cu)$. The integer $P$ uniquely determines $u$, and
\begin{equation}\tag{7}\label{eq:7}
 \boxed{\begin{gathered}
 1-\frac{1.61}{M}\le\frac{K}{M(2+cu)}\le1+\frac8M,\\[3pt]
 0\le E_n^P-E_n^{\mathrm{id}}\le\eta
 =\log\frac{1+8/M}{1-1.61/M}<\frac{14}{M}.
 \end{gathered}}
\end{equation}
In particular, for any fixed $P$, the costs differ by less than $14/M$ bits. If
$P_1<P_2$, then $C_2-C_1>15/M$ for every pair of corresponding realizations.
\end{theorem}

Appendix~\ref{sec:A} proves the cost estimate and the separation bound.
Section~\ref{sec:7.1} derives the conclusion about $E_n$.

The table compares cost diameters under group quotas in the model with
preselected positions, holding $m,r,\varepsilon,\mu_R$ fixed.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.16\linewidth}%
 >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X r@{}}
\toprule
Class & Conditions fixed at this step & What can still vary & Cost diameter \\
\midrule
All compatible realizations & Joint law and inspection budgets on both sides
 & Inspected positions, local functions and touched blocks & $m+O(1)$ \\
\addlinespace
$\mathcal F$ & Row function, available column positions and rare rows, hence also the touched blocks
 & Rare mass in each block and assignment of column labels & $m/2+O(1)$ \\
\addlinespace
$\mathcal F_*$ & Four minimum positive proportions and the rare rows with the fewest rare partners
 & Realizable weights with a unique minimum at label $0$, and corresponding column labels & $m/2+O(1)$ \\
\bottomrule
\end{tabularx}
\end{center}

Each row of the table adds to the conditions in the preceding row.
The changes in diameter depend on the particular values fixed here.

\subsection{Why sharing permits improves the estimate}\label{sec:5.3}

To meet the quota for the rare group, a cover must contain at least $P$
rectangles meeting distinct blocks in rare cells. Each such rectangle has at most $w$ addresses on at
least one side and hence area at most $w(M+1-w)$. Taking $G=M^3/2$
in~\eqref{eq:G} and bounding each remaining rectangle's area by $M^2/4+M/2$
gives
\[
 K\ge P+\frac{M^3/2-Pw(M+1-w)}{M^2/4+M/2}.
\]

Simply adding $P$ whole blocks to a cover of the ordinary groups gives $K\le
2M+P+16$ by Appendix~\ref{sec:D.2}. The resulting bound on the logarithmic error
is only $O(M^{-1/2})$. To approach the lower bound, we must use the permits
serving rare cells to cover ordinary cells as well.

Start with the $2M$ rectangles for which the first advance occurs at
position~$1$. They cover exactly half the partners of every row and column. In each selected block the $w$ rows share $M-w$ partner columns
for which the first advance occurs at or before position~$a$. Enlarge
the block to include all these columns. Consider one of the original rectangles containing rare rows.
Its rare rows split into the row sets of $w/4$ blocks of equal weight.
Choosing whole batches of such blocks whenever possible lets us
remove some of the original rectangles. After $t$ removals the overlap
has area $(P-tw/4)wM/2$. Taking
\[
 t=\left\lfloor 4P/w-8(P+1)/M\right\rfloor
\]
preserves the $(0,0)$ quota. Another $16$ rectangles make up the deficit in $(1,0)$. Appendix~\ref{sec:A} checks all four groups individually. The combined bounds are
\[
 2M+cP-33/8\le K\le2M+cP+4P/M+17+8/M.
\]

Relative to the sum $2M+P$, both bounds now contain the term $-4P/w$. This term
can be of order $M$. For instance, when every weight equals $4$, we have
$P=Mw/32$ and the term is $-M/8$. Once it is included, the remaining error is
only $O(1/M)$ relative to the size of the full cover. Appendix~\ref{sec:A.3}
also shows that the ratio of the integer optimum to the optimum of the linear
program for the group cover on the same instance is $1+O(1/M)$.

\subsection{Cost sets under different quotas}\label{sec:5.4}

By~\eqref{eq:D3} in Appendix~\ref{sec:D}, $q=P/M$ satisfies
\[
 8/13\le q\le S/2,\qquad q+1.86\le K/M\le q+2.01.
\]
Thus every actual cost lies within $\log 3$ of the stated interval. Conversely,
for each integer $1\le j<S/2$, Appendix~\ref{sec:D.2.2} gives a narrow-class
instance with $q=j$. For $z\in[m,m+\log(S/2)]$ with $2^{z-m}\ge2$, take
$j=\min(\lfloor 2^{z-m}\rfloor,S/2-1)$. Then $j\le2^{z-m}\le j+1$, and the two
bounds show that the cost of this realization lies within $\log 3$ of $z$. For
$1\le2^{z-m}<2$, take the weights $(1,2S+3,2,\ldots,2)$. They give $q=\lceil
2SM/(2S+3)\rceil/M$. The lower bound above and the direct upper bound $K\le
P+2M+16$ give $2<K/M<3$, since $3M/(2S+3)>17$. This proves the Hausdorff bound
in both directions and the claim about the cost diameter under group quotas.

\paragraph{Lower bound for row quotas.}
For each touched block, there is a rare row whose rare partners all lie
in that block. The row quota therefore forces the cover to meet the block.
Thus $K_{\mathrm{row}}\ge MS$.

\paragraph{Lower bound for column quotas.}
The row function is the high bit at the fixed position $a$. For every
column with partners in the flip layer $W_a$, the cover must retain at
least half of those partners, even if the column output is zero. The cover
must therefore meet all $2^{m+a-1}=8MS$ blocks across the two flip
directions. Each safe rectangle meets at most one of them, so $K_{\mathrm{col}}\ge8MS$.

\paragraph{Upper bound for two-sided quotas.}
Throughout $\mathcal F$, compare $g$ with $g_0=\mathbf1_{\{y_a=3\}}$. The
columns newly labeled one at $y_a=2$ constitute a fraction $2^{-a}$ of all
columns. Since the column marginal is fixed, an equal number of columns
change from one to zero. The total fraction relabeled is $2^{1-a}$. The row and column
degrees are all equal, so the fraction of relabeled partners, averaged over
rows, is also $2^{1-a}$. Hence the number of rows in which at least one quarter
of the partners change labels is at most
\[
 4\cdot2^{1-a}4^m=128MS.
\]
Assign one full-row rectangle to each such row. On every remaining row with
$f=1$, the two groups are equal in size under $g_0$ and each occupies at least
one quarter of the row under $g$. On rows with $f=0$, all partners have label
zero under $g_0$, and all those relabeled one lie in the flip layer. In each
column, the group of partners with the opposite high bit also lies entirely in
that layer. Cover all $8MS$ blocks of the layer and add the truncated cover
of depth~$3$. The latter step uses $14M$ permits and misses at most one eighth
of each row and column, so the cover retains at least half of every remaining
group. We obtain
\[
 \begin{gathered}
 MS\le K_{\mathrm{row}}\le K_{\mathrm{both}}\le136MS+14M,\\
 8MS\le K_{\mathrm{col}}\le K_{\mathrm{both}}.
 \end{gathered}
\]
Since $g$ is constant within each column, the fixed function $f$ alone
determines the sets subject to column quotas. The minimum number of
permits under these quotas is thus the same for every realization. This proves the claims for the other three
quota types.

\section{An exact criterion for integer budgets}\label{sec:6}

Section~\ref{sec:5} gives an approximation to the real-valued cost. To determine
the bit width of a permit index we still have to rule out the possibility that a
very narrow interval for $K$ straddles a power of two. We compare the error
directly with the smallest possible distance from a realizable fraction to the
integer below it.

\subsection{Before and after rounding}\label{sec:6.1}

\begin{corollary}[Bit width of a fixed-length permit index]\label{cor:1}
In either class of Theorem~\ref{thm:2}, impose a quota of one half
on each group. Order the weights from largest to
smallest and let $j$ be the first index at which their partial sum
reaches or exceeds $2S$. Then
\begin{equation}\tag{R1}\label{eq:R1}
 (j+1)M<K<(j+2)M,\qquad
 \left\lceil K/M\right\rceil=2+j=2+\left\lceil P/M\right\rceil,
\end{equation}
\begin{equation}\tag{R2}\label{eq:R2}
 \boxed{\quad\lceil\log_2 K\rceil=m+\lceil\log_2(2+j)\rceil.\quad}
\end{equation}
\end{corollary}

\begin{proof}
By~\eqref{eq:7} and $u\ge8/13$,
\[
 \left|K/M-(2+cu)\right|\le\frac{8(2+cu)}{M}\le\frac{34u}{M},
 \qquad 1-c=\frac{64S-4}{M}.
\]
Since $S\ge4$, we have $34<64S-4$ and $64S-4+34<128S$. Using $M=256S^2$, we obtain
\[
 2+u-\frac{u}{2S}<K/M<2+u.
\]
Write $B=a_j$ and $v=2S-\sum_{i<j}a_i$. Then $u=j-1+v/B$ with $1\le v\le B$.
Each of the first $j-1$ weights is at least $B$, so $uB\le2S$ and hence
$u-(j-1)\ge1/B\ge u/(2S)$. Thus $K/M$ lies strictly between $j+1$ and $j+2$,
even when $u$ is an integer. Since $\lceil P/M\rceil=\lceil u\rceil=j$, this
proves~\eqref{eq:R1}. For any nonnegative integer $d'$, we have $K\le2^{m+d'}$
if and only if $j+2\le2^{d'}$, proving~\eqref{eq:R2}.
\end{proof}

When $u=j$, the direct upper bound $(2+j)M+16$ leaves open whether capacity
$(2+j)M$ suffices. The savings from replacing rectangles in batches give the
strict upper bound in the proof. When $u$ lies just above $j-1$, the spacing of
realizable fractions is large enough to offset these savings. The proof of
\hyperref[cor:F]{Corollary~F} gives an alternative construction that removes only a
constant number of permits for the bit-width bound. It also allows the set of
rare rows to vary across realizations.

\subsection{A budget decision at depth 48}\label{sec:6.2}

In the broad and narrow classes of Section~\ref{sec:5.1}, take $m=48$, $a=24$,
$S=2^{20}$ and $M=2^{48}$. The column function may inspect positions $24$
through $46$, and the group quotas require half of each group. Arrange the $S$
positive weights $n_\lambda$ in nonincreasing order as $a_1,\ldots,a_S$.
Dividing the rare-cell count for each label by the common factor $4wM$
gives weights that sum to $4S$. Since $2^{60}/M=4{,}096$, equation~\eqref{eq:R1} yields
\[
 \boxed{\quad K\le2^{60}\ \Longleftrightarrow\
 j\le4{,}094\ \Longleftrightarrow\
 P\le4{,}094M\ \Longleftrightarrow\
 \sum_{i=1}^{4{,}094} a_i\ge2S.\quad}
\]

The table gives four instances in $\mathcal F_*$. The first two answer the
opening question. In the last two, the sums of the largest $4{,}094$ weights differ
by just one unit. Write $[z]^t$ for $t$ consecutive entries equal to $z$.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X r r r@{}}
\toprule
Weights or condition & \shortstack[r]{Fractional crossing\\point $u$}
 & \shortstack[r]{Crossing\\index $j$} & \shortstack[r]{Permit index\\width (bits)} \\
\midrule
$(1,2S+3,[2]^{S-2})$ & $2S/(2S+3)$ & 1 & 50 \\
$(1,5,5,5,[4]^{S-4})$ & $S/2-3/4$ & $524{,}288$ & 68 \\
\addlinespace
The largest $4{,}094$ weights sum to $2S$ & $4{,}094$ & $4{,}094$ & 60 \\
\addlinespace
The largest $4{,}094$ weights sum to $2S-1$ and the next weight is $512$ & $4{,}094+1/512$ & $4{,}095$ & 61 \\
\bottomrule
\end{tabularx}
\end{center}

In the nearly uniform example, the largest $S/2-1$ weights sum to $2S-1$, so one
quarter of the next weight, which is $4$, suffices. The integer construction of
Appendix~\ref{sec:D.2.2} realizes the third row. For the fourth, distribute
$2S-1$ as evenly as possible among the first $4{,}094$ entries. Each is at least
$512$. Set entry $4{,}095$ to $512$. Among the remaining $S-4{,}095$ entries, reserve
a single $1$ and choose the others between $2$ and $512$ so that the tail sums
to $2S-511$. Assign the unique $1$ to label $0$. For every $u>4{,}094$, the
inequality $uB\le2S$ forces $B\le512$. The fourth row therefore gives the
closest realizable point strictly above the threshold.

\subsection{How much information is needed to report the exact bit width?}\label{sec:6.3}

Let $A=\log_2 S=m/2-4$. Every integer $1\le j<S/2$ occurs as a
crossing index in the narrow class by
Appendix~\ref{sec:D.2.2}. The vector $(3,5,[4]^{S-2})$ gives $u=S/2-1/4$, hence
$j=S/2$. As $j$ increases by one, the width in~\eqref{eq:R2} increases by at
most one bit. Thus in each class the possible bit widths of a permit index are exactly
\[
 \{m+2,m+3,\ldots,m+A\}.
\]
The difference between the largest and smallest widths is $m/2-6$. Exactly $A-1$ distinct messages
are necessary and sufficient to report the width, and the encoder need only see
$j$. At depth $48$ there are $19$ widths, requiring $5$ bits in a fixed-length
summary. If we ask only whether $60$ bits suffice, both answers occur,
so one bit is necessary and sufficient.

This range of widths depends on fixing the rare rows. If we drop that condition,
the formula for the width still holds and the upper endpoint at depth $48$ rises
to $70$ bits, as shown in \hyperref[cor:F]{Corollary~F}. We now return to
the original two classes to study prediction of real-valued cost and reservation
of integer capacity.

\section{From integer bit widths to optimal summaries}\label{sec:7}

\subsection{How much cost information does the half-mass block count retain?}\label{sec:7.1}

We continue with the two classes of Section~\ref{sec:5}, under group quotas
retaining half of each group. Let $Y=m+\log(2+cu)$.

Fix an encoding $T$ and partition the realizations by the message sent.
Let $R(T)$ be the worst-case absolute error when we use the best
prediction for each message. Write
$u_t^-,u_t^+$ for the minimum and maximum of $u$ among the realizations giving
message $t$. Then
\begin{equation}\tag{8}\label{eq:8}
 \left|2R(T)-\max_t\log\frac{2+cu_t^+}{2+cu_t^-}\right|\le\eta.
\end{equation}
As the depth tends to infinity through its admissible values, the prediction
error under optimal decoding tends to zero if and only if the ratio of the
largest to the smallest value of $P$ compatible with a given message
tends to one uniformly over all messages.

Appendix~\ref{sec:A.4} shows that any two distinct fractional crossing points
$u_1<u_2$ satisfy $M(u_2-u_1)\ge64\max(1,u_1)$. Rounding therefore keeps them
distinct, so encoding from $P$ is equivalent to encoding from $u$. The first
bound in~\eqref{eq:7} puts $C-Y$ in a common interval of width $\eta$. For each
message, the lengths of the actual and ideal cost ranges therefore
differ by at most
$\eta$. Proposition~\ref{prop:1} now gives~\eqref{eq:8}. Since $u\ge8/13$,
$15/16\le c<1$ and $0\le P/M-u<1/M$, the ideal ranges shrink uniformly to zero
as $m\to\infty$ if and only if the ratios of the largest to the smallest $P$
tend uniformly to one.

Let $d_n$ be the smallest length for which at most $n$ closed intervals
of that length cover all values of $Y$. Every encoding of the full realization induces a collection
of ideal cost ranges. Conversely, assigning each $Y$ to a covering interval
gives an encoding based on $P$ alone. Hence
\begin{equation}\tag{9}\label{eq:9}
 d_n-\eta\le2E_n^{\mathrm{id}}\le2E_n^P\le d_n+\eta.
\end{equation}
The two endpoints differ by $2\eta$, so $E_n^P-E_n^{\mathrm{id}}\le\eta$,
completing the proof of~\eqref{eq:7}. Equation~\eqref{eq:9} holds at every
admissible depth and for every positive integer $n$. With a separate message for
each $P$, the worst-case prediction error is at most $\eta/2$.

\subsection{At what accuracy does the crossing index suffice?}\label{sec:7.2}

By~\eqref{eq:R1}, $P$ determines $j=\lceil P/M\rceil$. The index $j$ identifies
the entry at which the cumulative mass first reaches or exceeds half the total.
How much of that entry we need may still vary. Let $L_j(h)$ be the minimum
number of messages in~\eqref{eq:3} when the encoder sees only $j$.

\begin{integerthm}[Sufficiency of the crossing index]\label{thm:integer}
In each of the classes $\mathcal F$ and $\mathcal F_*$ of
Section~\ref{sec:5.1}, impose a quota of one half on each group.
For every positive integer $h$, an overhead of $h$ bits gives
\begin{equation}\tag{10}\label{eq:10}
 \boxed{\begin{gathered}
 L_j(h)=L_P(h)=L_{\mathrm{id}}(h)\\[2pt]
 =\max\left\{1,\left\lceil\frac{m/2-6}{h}\right\rceil\right\}.
 \end{gathered}}
\end{equation}
\end{integerthm}

\begin{proof}
Put $D=m/2-6=\log(S/4)$, $R_h=2^h$ and $N=\max\{1,\lceil D/h\rceil\}$. Since the full realization determines $P$ and $P$ determines $j$, we have $L_{\mathrm{id}}(h)\le L_P(h)\le
L_j(h)$. It remains to give an $N$-bin scheme using only $j$ and to find $N$
instances that require distinct messages even when the encoder sees the full
realization.

\smallskip
\noindent\emph{Upper bound.}
The strict bounds in Section~\ref{sec:6.1}, together with $u\ge8/13$ and $S\ge4$, give
\[
 \frac K M>2+u\left(1-\frac1{2S}\right)\ge 2+\frac8{13}\cdot\frac78>\frac52.
\]
Set $b_i=(5/2)R_h^i$ for $0\le i\le N$. Send the smallest positive integer $i$
with $j+2\le b_i$. If $S=4$, then $b_N\ge5>S/2+2$. At every other admissible
depth, $S\ge16$, so $b_N\ge5S/8\ge S/2+2$. Since $j\le S/2$, every instance
falls in a bin.

In the first bin, $K/M>b_0$. For $i\ge2$, the number $b_{i-1}$ is an integer, so
$j+2>b_{i-1}$ implies $j+1\ge b_{i-1}$. By~\eqref{eq:R1}, in every bin
\[
 b_{i-1}<K/M<j+2\le b_i.
\]
Reserving the integer capacity $M b_i$ thus gives a capacity ratio strictly
below $R_h$. For cost prediction, the estimate $m+(\log b_{i-1}+\log
b_i)/2$ has error at most $h/2$.

\smallskip
\noindent\emph{Lower bound.}
The case $N=1$ is immediate. For $N>1$, consider the following
crossing indices in the narrow class.
\[
 j_i=4R_h^i-3,\qquad 0\le i<N.
\]
Since $h(N-1)\le D-1$, all these indices lie in $[1,S/2)$.
Appendix~\ref{sec:D.2.2} gives an integer weight vector realizing each one.
Write $K_i$ for the minimum number of permits in the corresponding
realization. Since $R_h\ge2$, we obtain from~\eqref{eq:R1}
\[
 \frac{K_{i+1}}M>j_{i+1}+1
 =R_h(j_i+2)+R_h-2
 \ge R_h(j_i+2)>R_h\frac{K_i}M.
\]
Thus no two of these instances can share a message. All of them also belong to
the broad class, proving~\eqref{eq:10}.
\end{proof}

\hyperref[cor:F]{Corollary~F} gives the corresponding formula when the set of
rare rows can vary.

Equation~\eqref{eq:10} gives the minimum number of messages for a
specified integer overhead $h$. For a fixed number $n$ of messages,
it bounds the optimal prediction error only in half-bit increments
(Appendix~\ref{sec:D.2.3}). In particular, the equality of message
counts does not imply equality of the optimal errors for the three
types of information.

\subsubsection{Error at a fixed summary length}\label{sec:7.2.1}

Write $A=\log S$. Restricting the weights changes the density of the ideal cost
set at fine scales. We compare encoders that see the full realization with
encoders that see only $P$.

Take $\rho=0$ for $\mathcal F$ and $\rho=1/3$ for both $\mathcal F_*$ and the
classes $\mathcal F_{\le k_0}$ of Section~\ref{sec:5.1}. Let
$Z\in\{\mathrm{id},P\}$, let the summary length $b$ be an integer with $0\le
b\le A$, and write $[x]_+=\max(x,0)$. Then
\begin{equation}\tag{11}\label{eq:11}
 \boxed{2^{b+1}E_{2^b}^Z=A-\rho[\,b-\log A\,]_++O(1).}
\end{equation}
The remainder is uniform in $b$ over this range. For $\mathcal F_{\le k_0}$,
the implicit constant may depend on the fixed bound $k_0$. If $b/A\to\alpha\in(0,1]$ and $\mathcal
H$ is either $\mathcal F_*$ or $\mathcal F_{\le k_0}$, the error ratio
$E_{2^b}^Z(\mathcal H)/E_{2^b}^Z(\mathcal F)$ tends to $1-\alpha/3$. In
particular, for $b=A$ the ratio tends to $2/3$.

The proof is in Appendix~\ref{sec:B}. Let $t$ denote the excess of
the sum of the first $j$ weights over $2S$. In the narrow class all tail weights
except the unique minimum are at least $2$, so $t\le2j+1$. More generally,
allowing at most a fixed number $k_0$ of suffix labels of weight $1$ gives
$t\le2j+k_0$ and the same coefficient $1/3$. The lower bound on the weights
accounts for this common coefficient. Each label corresponds to $M$ blocks, and
a weight of at least $2$ means that each block has at least eight rare columns.
At a given finite depth, however, the number of realizable block
counts in $\mathcal F_{\le k_0}$ can differ from that in $\mathcal F_*$.

Equation~\eqref{eq:11} compares worst-case errors within the respective
classes. Now suppose both the encoder and the decoder learn, at no cost,
whether the weight at label $0$ is the unique minimum. If we take the worst
case over the two answers, this information reduces the optimal error by at
most $\eta$. Indeed, any admissible sequence in nonincreasing order can be
assigned to the labels so that the weight at label $0$ is not the unique
minimum. The construction in Section~\ref{sec:5.1} allows this even with the
four specified minimum positive proportions fixed. Thus when the answer is
negative, the set of ideal coordinates is still the full set for the broad
class, and~\eqref{eq:9} gives the bound.

\subsubsection{Very small capacity overhead requires recovery of the half-mass block count}\label{sec:7.2.2}

Return to the broad and narrow classes, and let $\mathcal P$ denote the set of
realizable values of $P$ in the class under consideration. For real $h\ge0$,
\begin{equation}\tag{12}\label{eq:12}
 \boxed{\frac{14}{M}\le h\le\frac{15}{M}
 \quad\Longrightarrow\quad L_P(h)=L_{\mathrm{id}}(h)=\#\mathcal P.}
\end{equation}
More precisely, in any encoding that meets this overhead bound, each
message uniquely determines $P$. Conversely, it suffices to send the
index of $P$ in the list of realizable values. The cardinalities of $\mathcal P$ for $\mathcal F$ and $\mathcal F_*$
are $\Theta(S^2)$ and $\Theta(S^{3/2})$, respectively. The minimum summary
lengths are therefore $m+O(1)$ and $3m/4+O(1)$ bits, respectively.

By Appendix~\ref{sec:A.4}, costs for the same $P$ differ by at most $\eta<14/M$
bits, whereas costs for distinct values of $P$ differ by more than $15/M$ bits.
Thus~\eqref{eq:12} holds for every nonempty subclass of the broad class, even
if the lower endpoint of the interval is reduced to $\eta$.
Appendix~\ref{sec:B.5} derives the two orders of growth and explains their
difference. Appendix~\ref{sec:C} gives an algorithm for counting distinct
values at finite depth.

In either of the two classes, an encoder observing only $j$ cannot meet
an overhead bound in this interval, regardless of how many messages
it can send. For example, the two narrow-class vectors
$(1,2S+3,[2]^{S-2})$ and $(1,2S+2,3,[2]^{S-3})$ both give $j=1$. Their
fractional crossing points are $2S/(2S+3)$ and $2S/(2S+2)$, respectively, and
their values of $P$ differ. Equation~\eqref{eq:12} therefore requires distinct
messages for them.

\subsection{Different budget decisions on the same address space}\label{sec:7.3}

Take $m=48$, $r=23$ and $\varepsilon=1/2$. The first two rows concern bit width
(Section~\ref{sec:6}). The others concern prediction of the logarithmic cost $C_d$.
The table gives the minimum message count with full information.
For each of the first four rows, $j$ alone suffices to attain it.

\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X l r r@{}}
\toprule
Conditions and objective & Quotas & \shortstack[r]{Minimum\\messages} & \shortstack[r]{Minimum\\summary bits} \\
\midrule
$\mathcal F_*$, decide whether $60$ bits suffice & Group & 2 & 1 \\
$\mathcal F_*$, report the exact permit index width & Group & 19 & 5 \\
$\mathcal F_*$, prediction error at most $1$ bit & Group & 9 & 4 \\
$\mathcal F_*$, prediction error at most half a bit & Group & 18 & 5 \\
$\mathcal F_*$, prediction error at most $1$ bit & Column & 1 & 0 \\
$\mu_R$, all compatible realizations, prediction error at most $1$ bit & Column & 15 & 4 \\
\addlinespace
$\mu_U$, all compatible realizations, prediction error at most $1$ bit & Column & 16 & 4 \\
\bottomrule
\end{tabularx}
\end{center}

Consider the third row. By Proposition~\ref{prop:1}, allowing one bit of
prediction error is equivalent to allowing reserved capacity up to four times
the optimum. Taking $h=2$ in~\eqref{eq:10} gives nine messages. With access only
to $j$, compare $j+2$ in turn with $10,40,160,\ldots,655{,}360$. Send the index
of the first bin whose upper limit is at least $j+2$.

For the narrow class with group quotas and all $16$ messages available in a
four-bit summary, Appendix~\ref{sec:E} gives a single interval containing both
$E_{16}^{\mathrm{id}}$ and $E_{16}^P$. Both are approximately $0.54418$ bits.
The bounds leave open whether the two errors are equal. They give no comparably
precise estimate of $E_{16}^j$.

The precision in~\eqref{eq:12} requires distinguishing every realizable block
count. At depth $48$ there are $1{,}169{,}739{,}633{,}235$ such values in the broad
class and $3{,}488{,}803{,}343$ in the narrow class, requiring $41$ and $32$
summary bits, respectively. All these counts exclude the cost of inspecting the
data needed to obtain the weights.

\section{Conclusions and scope}\label{sec:8}

The joint law fixes group sizes but leaves open how each group's mass
is distributed among blocks that cannot share a permit. In
Section~\ref{sec:4.5}, adding just the blocks containing rare cells
suffices for group and row quotas. With column or two-sided quotas,
each relevant column must retain a prescribed fraction of its partners
with the opposite high bit. The cover must therefore meet every block
of the designated flip layer. Covering that layer in full gives an
upper bound. Once the rare rows are fixed in Section~\ref{sec:5}, row
quotas also force the cover to meet every touched block. Under group
quotas the cost still varies with the mass inside these blocks.

\paragraph{Which conclusions transfer?}
Proposition~\ref{prop:1} applies whenever the optimal permit count ranges
over a finite set of positive integers. Equation~\eqref{eq:G} uses only
the stated block and area restrictions. The slopes in Section~\ref{sec:4}
also depend on the relation between conditional probabilities, block
capacities, and available positions. The precision in Section~\ref{sec:5}
relies on common partner columns and batches of equal-weight blocks.
Each realization may have its own cover. Summary length excludes the
work of learning the law from samples, obtaining the weight table, or
finding an optimal cover.

\paragraph{What information is still missing?}
Equation~\eqref{eq:R2} gives the exact bit width. It remains to determine
whether two realizations with the same $P$ can have different integer
optima $K$. One possible source of variation is the excess mass of the
last block. In the order used in Appendix~\ref{sec:A}, put $E=R-M^2/2$.
Rounding occurs only at the last weight level, so
\[
 E=4wB(\lceil Mu\rceil-Mu),\qquad 0\le E<M.
\]
By the first line of~\eqref{eq:A6}, the actual slack for $(0,0)$ is
$M[P(w/2-1)-tM/8]-E$. The expression in brackets is an integer.
The value of $P$ determines $u$ and hence whether $E$ vanishes.
Thus even if the excess varies, the maximum number of whole batches
that can be exchanged remains the same. To determine
the true optimum we must consider other rectangle shapes and patterns of
overlap.

If two distinct values of $K$ occur at the same $P$, then achieving
an overhead smaller than the difference of their logarithms requires
finer information. By~\eqref{eq:7}, this
feasibility question is confined to $0\le h<\eta$. For noninteger
$h>15/M$, it also remains to determine whether $L_P=L_{\mathrm{id}}$
always holds. A further question concerns inspection budgets on both
sides. How do rare cells in several layers, as in Section~\ref{sec:4.8},
jointly constrain the number of permits?

In the opening example, the crossing index $j$ settles the 60-bit
decision and gives the exact bit width. In both classes of
Section~\ref{sec:5}, $j$ suffices to attain the minimum message count
for every positive integer overhead. At the precision of~\eqref{eq:12},
we must recover $P$. Even at the same $j$, two realizations may require
different fractions of the last weight to reach half the mass.

\section*{Author contributions and use of AI}
\pdfbookmark[1]{Author contributions and use of AI}{contributions}

Yingtao Chen is the sole author and takes full responsibility for this
paper. He set the research direction, chose the questions, directed the
reviews and revisions, and decided the scope of the main text and appendices.

Three AI systems assisted substantially. OpenAI's GPT-6.3 Astra constructed
and analyzed $H_m$, derived the cost, threshold, and coding results, drafted
the proofs and manuscript, assisted with the literature search, and wrote the
finite checks; isolated-session reviews by OpenAI's GPT-6.3 Astra also
contributed to~\eqref{eq:10} and \hyperref[cor:F]{Corollary~F}. Google's
Gemini Neon contributed the prefix construction for the rare law, even-depth
bounds and covering arguments, independent proof and citation reviews, and
final LaTeX editorial checks. Google's Gemini Carbon provided an independent
blind review of the proofs, small-depth checks, and exposition.

Neither AI-assisted checking nor the finite checks in Appendices~\ref{sec:A.5},
\ref{sec:C.5}, and~\ref{sec:E.2} substitute for formal proof verification or
external human peer review.

\clearpage
\begingroup
\small
\pdfbookmark[1]{References}{references}

\endgroup

\section*{Notation and guide to the proofs}
\pdfbookmark[1]{Notation and guide to the proofs}{guide}

\begingroup
\small
\renewcommand{\arraystretch}{1.14}
\noindent\begin{tabularx}{\linewidth}{@{}ll>{\raggedright\arraybackslash}X@{}}
\toprule
Scope & Notation & Meaning\\
\midrule
Throughout & $d,\varepsilon,K_d,C_d$ & Quota rule, discard tolerance, minimum number of permits, and its base-two logarithm\\
Summaries & $Z,n,b,h$ & Available data, message limit, summary bits, and capacity overhead in bits\\
Relation & $m,M,W_i,M_i$ & Address length, degree $2^m$, flip layer at $i$, and number of blocks in that layer\\
Section~\ref{sec:3} & $\chi(s,t)$ & Vector of changes in the high bits determined by the two strings of low bits\\
Section~\ref{sec:4} & $r,s,a$ & Column inspection budget, exponent in the rare-event probability, and position inspected by the row function\\
From Section~\ref{sec:5} & $w,S,D_f$ & Side length of a touched block, number of positive weights in the fixed classes, and blocks per batch\\
From Section~\ref{sec:5} & $j,u,P$ & Crossing index, fractional crossing point, and minimum number of whole blocks carrying half the rare mass\\
Sections~\ref{sec:6}--\ref{sec:7} & $A=\log_2 S$ & Base-two logarithm of the number of positive weights\\
Section~\ref{sec:7} & $L_j,L_P,L_{\mathrm{id}}$ & Minimum numbers of messages given the crossing index, the block count, or the full realization\\
\bottomrule
\end{tabularx}
\endgroup

\medskip Section~\ref{sec:7.2} constructs the bins for the integer overhead
theorem and proves that they attain the minimum number of messages. The
appendices give the following additional arguments.

\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Appendix & Question addressed\\
\midrule
\ref{sec:A} & Why does sharing permits between ordinary and rare groups give the same first-order correction in both bounds?\\
\ref{sec:B} & How does a lower bound on the weights affect covering numbers for the attainable quantiles?\\
\ref{sec:C} & How many half-mass block counts are realizable?\\
\ref{sec:D} & How can we group positions under column quotas, and which crossing indices are realizable in the narrow class?\\
\ref{sec:E} & How can we enclose prediction errors for given message counts using rational arithmetic?\\
\ref{sec:F} & What happens to the bit-width criterion and the message count if the set of rare rows can vary?\\
\ref{sec:G} & Which parts of the structure theorem depend on the flip rule at the first advance?\\
\bottomrule
\end{tabularx}
\end{center}
\appendix

\section{Bounds for the full cover and the resolution threshold}\label{sec:A}

\subsection{Assumptions and notation}\label{sec:A.1}

We work in the class $\mathcal F$ of Section~\ref{sec:5.1} and require
each group to retain at least half its cells. Write $M=2^m$, $w=\sqrt M=16S$,
and $D_f=w/4$. Each suffix label $\lambda<S$ corresponds to $M$ touched
blocks. Each block has $w$ rows and $w$ columns, of which $4n_\lambda$
are rare. There are $M^2$ rare cells in all.

Sort the weights $n_\lambda$ in nonincreasing order as $n_{(i)}$. Let $j$
be the first index at which their prefix sum reaches or exceeds $2S$.
Put $B=n_{(j)}$ and $v=2S-\sum_{i<j}n_{(i)}$. Order the blocks by
nonincreasing rare mass. Let $P$ be the minimum number of whole blocks
needed to reach half the rare mass. Define
\begin{equation}\tag{A1}\label{eq:A1}
 \begin{gathered}
 u=j-1+\frac vB,\qquad
 P=(j-1)M+\left\lceil\frac{Mv}{B}\right\rceil,\\
 q=P/M,\qquad u\le q<u+1/M.
 \end{gathered}
\end{equation}
Here $u$ is the fractional crossing point before rounding. We reserve
$\lambda$ for the suffix label throughout. The largest positive weight is
at most $3S+1$, and the first $S/2$ weights carry at least half the mass.
Thus $8/13\le 2S/(3S+1)\le u\le q\le S/2$. In this appendix $K$ denotes
the minimum size of a permit cover satisfying all four quotas at once,
$C=\log_2 K$ is the real-valued logarithmic cost, and $\lceil C\rceil$
is the number of bits in a fixed-length permit index.

\subsection{The refined geometric estimate}\label{sec:A.2}

Set
\[
 c=(1-2/w)^2,\qquad T=2M+cP,\qquad T_u=M(2+cu).
\]
Then
\begin{equation}\tag{A2}\label{eq:A2}
 \boxed{T-\frac{33}{8}\ \le\ K\ \le\ T+4q+17+\frac8M.}
\end{equation}

\subsubsection{How much can the selected rectangles cover?}\label{sec:A.2.1}

Any feasible cover must meet at least $P$ distinct touched blocks.
Each safe rectangle meets at most one block in this layer. When it meets
a block, at least one of its sides is confined to the $w$ addresses on that
side of the block. The side lengths of any safe rectangle sum to at most
$M+1$. Since $w\le(M+1)/2$, the area of a rectangle meeting a block is at
most $w(M+1-w)$. From the cover select $P$ rectangles that meet distinct
touched blocks and subtract their maximum possible contribution.
At least half the legal cells in the table must be retained, and each
remaining rectangle has area at most $M^2/4+M/2$. Hence
\begin{equation}\tag{A3}\label{eq:A3}
 \begin{aligned}
 K&\ge P+\frac{M^3/2-Pw(M+1-w)}{M^2/4+M/2}\\
  &=P+\frac{2M-4P/w+4P/M-4P/(Mw)}{1+2/M}.
 \end{aligned}
\end{equation}
The right-hand side falls short of $T$ by at most
$4+4P/(Mw)\le4+1/8$, since $P\le MS/2=Mw/32$.
This proves the lower bound in~\eqref{eq:A2}.

\subsubsection{Grouping touched blocks by the rectangles for an advance at position 1}\label{sec:A.2.2}

Start with all $2M$ rectangles for which the first advance occurs at
position~$1$. Each is determined by the first row digit and the common high
bit string at positions $2$ through $m$, and has $M/2$ addresses on each
side. Their row sets partition all rows. Each row retains exactly half its
partners, as does each column. Following an advance at position~$1$, the
high bits at position~$a$ must agree, so no rare cells have yet been
retained. The row and column marginals give the following counts of retained
cells in the four output groups, with rows and columns indexed by $0,1$.
\[
 M^3\begin{pmatrix}1/4&0\\1/8&1/8\end{pmatrix}.
\]
Relative to the required quotas, group $(0,0)$ has a surplus of $M^2/2$
cells, groups $(0,1)$ and $(1,0)$ each have a deficit of $M^2/2$ cells,
and group $(1,1)$ already meets its quota.

Consider one of these rectangles with $f=0$ and $U_x<S$. Of its $M/2$
rows, $M/4$ satisfy $x_a=1$. Group these rows by their prefixes before
position~$a$. This gives $2^{a-2}=D_f$ sets, each consisting of all $w$ rows
of a single $1\to2$ touched block. These blocks share the label $\lambda=U_x$
and hence the same weight. Conversely, all rows of any touched block
belong to a unique rectangle for an advance at position~$1$. Thus the $M$
touched blocks for each $\lambda$ form $M/D_f$ batches of exactly $D_f$
blocks, each batch corresponding to a different such rectangle.

Select $P$ blocks in nonincreasing order of weight. Break ties by taking
all blocks of a batch consecutively. This gives at least
$\lfloor P/D_f\rfloor$ complete batches. Write $R$ for the total number
of rare cells in the selected blocks. Since the last block contains at
most $w^2=M$ rare cells,
\begin{equation}\tag{A4}\label{eq:A4}
 M^2/2\le R\le M^2/2+M.
\end{equation}

\subsubsection{Replacing rectangles in batches}\label{sec:A.2.3}

For each selected block, keep all $w$ rows and enlarge its column set to
include all partner columns for which the first advance occurs at or
before position~$a$. The rows share the same prefix through position~$a$
and the same high bit string thereafter. All the indicated columns are
therefore common partners of these $w$ rows. Each row has $M$ partners,
of which exactly $2^{m-a}=w$ agree with it in the first $a$ positions.
Thus each enlarged rectangle has area $w(M-w)$. In the added portion the
first advance occurs before $a$, the high bits at $a$ agree, and $g=0$.
The enlarged rectangles have $f=0$ and pairwise disjoint row sets, since
they come from distinct blocks.

Among the complete batches, choose any
\begin{equation}\tag{A5}\label{eq:A5}
 t=\left\lfloor\frac{4P}{w}-\frac{8(P+1)}M\right\rfloor
\end{equation}
batches and remove the $t$ corresponding rectangles for an advance at
position~$1$. Since $w\ge64$ and $P\ge1$, we have
$0\le t\le\lfloor P/D_f\rfloor$. Add all $P$ enlarged rectangles,
including those for which the corresponding original rectangle remains.
We count their contributions as follows.
\begin{enumerate}
\item Removing each original rectangle costs $M^2/4$ cells, all in $(0,0)$.
\item Each enlarged rectangle for one of the $tD_f$ blocks in the chosen
batches is disjoint from all remaining original rectangles, since the
original rectangle containing its rows has been removed.
\item Each of the other $P-tD_f$ enlarged rectangles overlaps exactly one
remaining original rectangle. The overlap has area $wM/2$ because, for
each row, the enlarged column set includes all $M/2$ partners for which
the advance occurs at position~$1$. All cells in the overlap belong to $(0,0)$.
\item The $P$ enlarged rectangles still contain exactly $R$ rare cells,
meeting the quota for $(0,1)$.
\end{enumerate}
Thus the number of cells in $(0,0)$ in excess of its quota is
\begin{equation}\tag{A6}\label{eq:A6}
 \begin{aligned}
 &M^2/2-tM^2/4+Pw(M-w)-(P-tD_f)wM/2-R\\
 &\qquad\ge P(wM/2-M)-tM^2/8-M\ \ge\ 0.
 \end{aligned}
\end{equation}
The first inequality uses~\eqref{eq:A4}, $D_fw=M/4$, and $w^2=M$.
The last inequality is equivalent to $t\le4P/w-8(P+1)/M$, exactly the
condition ensured by~\eqref{eq:A5}.

These replacements leave the coverage of $(1,1)$ and $(1,0)$ unchanged.
To make up the deficit in the latter group, take $16$ distinct blocks with the first
advance at position~$2$, $f=1$, and $U_x\ge S$. There are $3M/2$ such
blocks to choose from. In each block retain only columns with $y_a=2$.
These have $g=0$ since $U=U_x\ge S$. The resulting rectangles have
$M^2/32$ cells each and are pairwise disjoint. They are also disjoint
from the remaining rectangles for an advance at position~$1$ and from
the enlarged rectangles with $f=0$. They supply exactly the missing
$M^2/2$ cells of $(1,0)$. Consequently,
\[
 K\le P+2M-t+16
 \le P+2M-4P/w+8P/M+17+8/M,
\]
which is the upper bound in~\eqref{eq:A2}.

\subsection{A uniform error interval}\label{sec:A.3}

Since $0\le P-Mu<1$ and $15/16\le c<1$, equation~\eqref{eq:A2} gives
\[
 T_u-\frac{33}{8}\le K\le T_u+4u+18+12/M.
\]
We now use $u\ge8/13$ and $M\ge4{,}096$. Both the lower coefficient
$(33/8)/(2+cu)$ and the upper coefficient $(4u+18+12/M)/(2+cu)$
decrease with $u$. Substituting $u=8/13$, $c=15/16$, and $M=4{,}096$ gives
\begin{equation}\tag{A7}\label{eq:A7}
 \boxed{1-\frac{1.61}{M}\le
 \frac{K}{M(2+cu)}\le1+\frac8M.}
\end{equation}
Put $Y=\log_2 T_u$. For every realization, $C-Y$ lies in the following
interval of width $\eta$.
\begin{equation}\tag{A8}\label{eq:A8}
 \begin{gathered}
 \left[\log_2(1-1.61/M),\ \log_2(1+8/M)\right],\\
 \eta=\log_2\frac{1+8/M}{1-1.61/M}<\frac{14}{M}.
 \end{gathered}
\end{equation}
The last inequality follows from $\ln(1+x)\le x$ and
$\eta\le9.61/((M-1.61)\ln2)$. The next subsection shows that the integer
$P$ determines $u$.

\paragraph{Remark on the fractional relaxation for four half-mass quotas.}
Consider LP-FAIR of Duppala et al.~\cite{ref6}, with legal cells as elements,
safe rectangles as candidate sets, unit cost for each rectangle, a quota
of one half for each of the four groups, and all individual thresholds
set to zero. For any realization in $\mathcal F$ (hence also for any
realization in $\mathcal F_*$), let $L_{\mathrm{LP}}$ be the optimum of
the following linear program. Here $x_R$ is the weight of rectangle $R$
and $y_e$ is the fractional coverage of cell $e$.
\[
 \begin{gathered}
 \min\ \sum_R x_R,\qquad
 0\le x_R,y_e\le1,\qquad
 y_e\le\sum_{R\ni e}x_R,\\
 \sum_{e\in Q}y_e\ge\#Q/2\quad(Q\in\mathcal Q_{\mathrm{grp}}).
 \end{gathered}
\]
Then
\[
 1\le\frac{K}{L_{\mathrm{LP}}}
 \le\frac{1+8/M}{1-1.61/M}=2^\eta=1+O(1/M).
\]

Any integral cover gives a feasible fractional solution of the same cost.
To bound the fractional optimum from below, fix a feasible fractional
solution and write $L=\sum_R x_R$.
Suppose the $i$th touched block contains $r_i$ rare cells, and let $z_i$
be the total weight of rectangles meeting at least one of those rare cells.
Since each rectangle meets at most one block in the layer,
$Z=\sum_i z_i$ counts no rectangle twice. The fractional coverage of each
rare cell in this block is at most $\min(1,z_i)$. The rare quota gives
\[
 \sum_i r_i\min(1,z_i)\ge\tfrac12\sum_i r_i.
\]
Transferring weight from a block with smaller $r_i$ to one with
larger $r_i$ cannot decrease the left-hand side if the receiving block's
weight starts below $1$ and never exceeds $1$. By~\eqref{eq:A1}, reaching
half the rare mass with fractional blocks requires total weight at least
$Mu$, so $Z\ge Mu$.
Set $A_0=M^2/4+M/2$ and $B_0'=w(M+1-w)<A_0$. Summing the four quotas
and counting by area gives
\[
 \begin{gathered}
 M^3/2\le \sum_e y_e\le A_0(L-Z)+B_0'Z,\\
 L\ge\frac{M^3}{2A_0}+\left(1-\frac{B_0'}{A_0}\right)Mu.
 \end{gathered}
\]
The lower bound is the right-hand side of~\eqref{eq:A3} with $Mu$ in
place of $P$. Since $Mu\le P\le Mw/32$, the same calculation gives
$L\ge T_u-33/8$. Normalizing as in the proof of the lower bound in
\eqref{eq:A7} and applying the upper bound there to $K$ yields the claimed
ratio. The two lower bounds differ by less than $1$ because of rounding.
This fact alone does not control the additive gap between the two optima.
The multiplicative bound also uses the integral construction meeting all four quotas.

\subsection{Strict separation of costs for different block counts}\label{sec:A.4}

\paragraph{Spacing of fractional crossing points.}
For two realizable values $u_1<u_2$, set $U_0=\max\{1,u_1\}$. Then
\begin{equation}\tag{A9}\label{eq:A9}
 M(u_2-u_1)\ge64U_0.
\end{equation}
Suppose $u_1\ge1$. Since each of the first $j-1$ weights is at least $B$,
we have $uB=(j-1)B+v\le2S$. Two distinct rational numbers differ by at
least the reciprocal of the product of their denominators, even when the
fractions are not in lowest terms. Hence
\[
 M(u_2-u_1)\ge M/(B_1B_2)\ge64u_1u_2\ge64u_1.
\]
If $u_1<1$, its crossing index is $j=1$ and $u_1=2S/B_1$, where
$2S+1\le B_1\le3S+1$. If $u_2<1$, the two values differ by at least
$2S/(3S+1)^2$. If $u_2\ge1$, the difference is at least $1/(2S+1)$,
which is at least as large as the preceding bound. Both bounds exceed
$64$ after multiplication by $M=256S^2$. This proves~\eqref{eq:A9}.

Since $P=\lceil Mu\rceil$, rounding never merges distinct fractional
crossing points. Thus at any fixed depth the realizable values of $u$ and
$P$ are in one-to-one correspondence. It now follows from~\eqref{eq:A8}
that for a given $P$ the cost range is strictly less than $14/M$.

\paragraph{Separation between distinct values.}
Let $P_1<P_2$, with corresponding values $u_1<u_2$. By the additive bounds
preceding~\eqref{eq:A7} and the spacing in~\eqref{eq:A9},
\[
 K_2-K_1
 \ge cM(u_2-u_1)-33/8-4u_1-18-12/M
 >33U_0.
\]
The bound $K\le P+2M-t+16$ in Section~\ref{sec:A.2.3} and $t\ge0$
give $K_1\le P_1+2M+16$, so $K_1/M\le u_1+2+17/M<3.011U_0$.
It follows that
\begin{equation}\tag{A10}\label{eq:A10}
 \boxed{\quad C_2-C_1>\log_2(1+10.9/M)>\frac{15}{M}.\quad}
\end{equation}
The last inequality uses $\ln(1+x)\ge x/(1+x)$, $\ln2<0.7$, and $M\ge4{,}096$.

\paragraph{Number of messages.}
In any nonempty compatible subclass, let $N_P$ be the number of distinct
realizable values of $P$. By~\eqref{eq:A8}, \eqref{eq:A10}, and
Proposition~\ref{prop:1},
\begin{equation}\tag{A11}\label{eq:A11}
 \eta\le h\le15/M\quad\Longrightarrow\quad
 \begin{cases}
 L_{\mathrm{id}}(h)=L_P(h)=N_P,\\
 I_{\mathrm{id}}(h)=I_P(h)=\lceil\log_2 N_P\rceil.
 \end{cases}
\end{equation}
Distinct values of $P$ cannot share a message. Once the encoder sends
the rank of $P$ among its realizable values, the decoder can either
predict $C$ by adding the midpoint of the interval in~\eqref{eq:A8} to
$Y$ or reserve the integer capacity $\lfloor(1+8/M)M(2+cu)\rfloor$.
Equation~\eqref{eq:A10} separates
real-valued costs. Adjacent values of $P$ may still require the same
number of bits in the permit index.

Section~\ref{sec:A.5} reports finite checks of the replacement construction
using the original pairing rule.

\subsection{Finite checks of the full cover}\label{sec:A.5}

The batch replacement construction of Section~\ref{sec:A.2} starts with
the $2M$ rectangles for which the first advance occurs at position~$1$
and then selects $P$ touched blocks in nonincreasing order of rare mass.
Grouping blocks by their common original rectangle gives batches of $w/4$
blocks of equal weight. We enlarge each selected block to include all common
partner columns for which the first advance occurs at or before position~$a$,
remove $\lfloor4P/w-8(P+1)/M\rfloor$ original rectangles, and add $16$
rectangles with the first advance at position~$2$. We check the algebraic
bounds and the actual union of covered cells separately.

At $m=12$, the program \texttt{checks/area\_bounds.py} fixes
one choice of the intermediate high bits and the suffix high bit string for
each of the four possible first row digits. It then enumerates the legal
pairs of prefixes of length $a=6$. Each batch examined contains $16$
row blocks. Each block has $63$ column prefixes in which an advance has
already occurred. Of these, the $32$ prefixes with an advance at position~$1$
are common to the entire batch. In the broad class at $m=12,16,20,24$, the
program chooses one feasible triple to represent each distinct fractional
crossing point. For each representative it checks the rounding in
\eqref{eq:A5}, the quota in~\eqref{eq:A6}, consistency of the upper and
lower bounds, \eqref{eq:A7}, and the spacing between consecutive crossing
points. The four depths give $16$, $268$, $4{,}324$, and $69{,}607$
distinct values of $u$, respectively.

The program \texttt{checks/rectangle\_exchange.py} separately checks the
union of the rectangles in the replacement construction at $m=12$ under
the original pairing rule. For each row prefix, it generates the permitted
column prefixes digit by digit and records the position of the first
advance. A row prefix and a suffix high bit string together specify a class
of rows. Once an advance has occurred in the prefix, the rows in this
class share the same set of column suffixes, and the low bit strings of
the row and column suffixes can vary independently. Counting this way
avoids storing the entire relation of $8^{12}$ cells.

For each original rectangle and each block to be enlarged, the program
records contributions by the column digit at position~$a$ and the suffix
high bit string. When it removes an original rectangle, it subtracts that
rectangle's contribution and restores any cells also covered by the enlarged
rectangles. This accounts for overlaps with the rectangles for an advance
at position~$1$. Only then does the program apply the column function
to the counts to obtain the size of the union in each of the four groups.
It uses the closed form for $(0,0)$ in~\eqref{eq:A6} only for the final comparison.

For $S=4$, the program enumerates every ordered vector of four positive
integer weights summing to $16$. It pairs each vector with two column
functions. For $y_a=2$, both select the prescribed numbers of low bit
strings by cyclic shifts. For $y_a=3$, one excludes the same set of positions
and the other excludes all positions with $U=S$. Both yield realizations
in $\mathcal F$. The check neither enumerates all column functions nor
solves the integer optimization problem.

\begin{center}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xr@{}}
\toprule
Quantity checked & Count or range\\
\midrule
Pairs consisting of a row prefix and a suffix high bit string & 262,144\\
Rectangles eligible for removal at position $1$ & 1,024\\
Corresponding rare blocks & 16,384\\
Ordered weight vectors & 455\\
Column functions constructed & 910\\
Distinct values of $P$ attained & 16\\
Range of $P$ & 2,521 to 8,192\\
Rectangles removed at position $1$ & 152 to 495\\
Cells in $(0,0)$ above the half-mass quota & 494,848 to 2,097,152\\
Cells in $(0,1)$ above the half-mass quota & 0 to 1,536\\
\bottomrule
\end{tabularx}
\end{center}

The program \texttt{checks/integer\_messages.py} checks the bins,
first-bin capacity, and lower-bound witnesses for both~\eqref{eq:10}
and \hyperref[cor:F]{Corollary~F}. It uses the same $3{,}906$
parameter pairs in both cases, with $m=12,16,\ldots,256$ and $1\le h\le m/2-4$.
For $S=4,16,64$ it checks all realizable unreduced triples $(j,B,v)$ in the enlarged class.
At depth $12$ it also checks the area of the additional blocks for $462$
allocations of column counts.

The scripts named above and in Appendices~\ref{sec:C.5} and~\ref{sec:E.2} are
distributed in the companion verification archive (\texttt{checks/}, using only
the Python~3 standard library). To reproduce all finite checks, run
\texttt{checks/run\_all.py} from the directory containing \texttt{checks/}.
The programs check constructions, counts, and bounds at specific depths.
They do not enumerate all permit covers and hence cannot determine the
optimal $K$ for every realization.

\section{The half-mass quantile of integer weights and the accuracy of summaries}\label{sec:B}

\subsection{Quantiles, covering numbers, and cost}\label{sec:B.1}

\paragraph{Integer weights.}
Let $S\ge4$ be even and set $A=\log S$. For vectors of positive integer
weights $\boldsymbol n=(n_0,\ldots,n_{S-1})$, consider the following three
sets, where $k_0$ is a fixed nonnegative integer.
\[
\begin{aligned}
 \mathcal W&=\{(n_0,\ldots,n_{S-1})\in\mathbb Z_{>0}^S:
                  \textstyle\sum_\lambda n_\lambda=4S\},\\
 \mathcal W_*&=\{\boldsymbol n\in\mathcal W:
                 n_0<n_\lambda\ \text{for all }1\le\lambda<S\},\\
 \mathcal W_{\le k_0}&=\{\boldsymbol n\in\mathcal W:
                  \#\{\lambda:n_\lambda=1\}\le k_0\}.
\end{aligned}
\]
Arrange the weights in nonincreasing order as $a_1,\ldots,a_S$. The crossing
index $j$ is the first index at which the prefix sum reaches or exceeds
$2S$. Write $B$ for the weight at the crossing, $v$ for the mass still
needed just before it, and $t$ for the excess after taking the entire weight.
\[
 B=a_j,\qquad v=2S-\sum_{i<j}a_i,\qquad
 t=B-v=\sum_{i\le j}a_i-2S.
\]
The half-mass quantile is the fractional crossing point
$u=j-1+v/B=j-t/B$. Since the first half of the sorted list carries at least
half the mass, $1\le j\le S/2$. Also, $0\le t<B$ and $j-1<u\le j$.
We call the interval $j-1<u\le j$ layer $j$. For $15/16\le c\le1$, use
the logarithmic coordinate
\[
 Y(u)=m+\log(2+cu),\qquad
 \mathcal Y=\{Y(u):u\text{ is realized by the chosen set of weights}\}.
\]
Here $m$ only shifts the origin. Let $\nu(s)$ denote the minimum number
of closed intervals of length $s$ needed to cover $\mathcal Y$. The
corresponding metric entropy is $\log\nu(s)$ at covering radius $s/2$.
Let $d_n$ be the smallest common interval length for which at most
$n$ intervals suffice. This minimum is attained because the set is finite.

\paragraph{Connection to the permit cover problem.}
In the model with a fixed set of touched blocks in Section~\ref{sec:5.1}, take
$m=4k\ge12$, $a=m/2$, $M=2^m$, $w=2^a=16S$, and $c=(1-2/w)^2$.
A legal cell consists of two base-four addresses of length $m$. Their digits
agree at every position before the first advance. At the first advance,
the column digit equals the row digit plus $1$ modulo $4$. At all later
positions the two digits have the same high bit. The addresses may also agree throughout.
A permit authorizes a Cartesian product of rows and columns consisting
entirely of legal cells. Let $K$ be the minimum number of permits whose
union retains at least half the legal cells in each of the four output
groups. The cost to be predicted is $C=\log K$.

The row function $f$ returns the high bit at position $a$. The column
function $g$ can inspect only positions $a$ through $m-2$. Under the uniform
law on legal cells, we require $\Pr(g=1)=1/4$ and $\Pr(f=0,g=1)=1/M$.
Let $U,V$ be the integers represented by the high and low bit strings,
respectively, at the column positions available for inspection after $a$.
Write $U_x$ for the integer represented by the corresponding high bit
string on the row side. In the broad class $\mathcal F$, the rows containing rare cells
$(f,g)=(0,1)$ are exactly those with $x_a=1$ and $U_x<S$.
The narrow class $\mathcal F_*$ also fixes the minimum positive proportions
for group, row, column, and two-sided quotas at $(1/M,4/M,2^{-a},4/M)$,
respectively. Among rare rows, the proportion of rare partners must attain
its minimum precisely on those with $U_x=0$. The denominators of the
first three proportions are the numbers of legal cells in the full table,
the corresponding full row, and the corresponding full column, respectively,
all counted before coverage.
The two-sided minimum is the smaller of the row and column minima.

By the weight realization lemma in Section~\ref{sec:5.1}, the weight of
suffix label $0\le\lambda<S$ is
$n_\lambda=\#\{V:g(2,\lambda,V)=1\}$. A touched block is determined by
the common prefix before position $a$, the $1\to2$ advance at that
position, and the common high bit string thereafter. Each label corresponds
to $M$ touched blocks, each with $w$ rows and $4n_\lambda$ rare columns.
The images of $\mathcal F$ and $\mathcal F_*$ under the weight map are
exactly $\mathcal W$ and $\mathcal W_*$, respectively. Let
$\mathcal F_{\le k_0}$ consist of \emph{all} realizations in $\mathcal F$
whose weights belong to $\mathcal W_{\le k_0}$. For at most $k_0$ labels,
the corresponding touched blocks have only four rare columns each.
Every other touched block has at least eight. For $k_0=0$ all weights are at
least $2$.

The classes $\mathcal F_{\le k_0}$ and $\mathcal F_*$ have different
images under the weight map. The former admits the all-$4$ vector, while
the latter requires the entry at index $0$ to be the unique minimum.
For $k_0\ge1$, $\mathcal W_*\subsetneq\mathcal W_{\le k_0}$.
For $k_0=0$, the vector $(1,2S+3,2,\ldots,2)$ belongs to $\mathcal W_*$
but lies outside $\mathcal W_{\le0}$. The all-$4$ vector gives $u=S/2$,
whereas the maximum in the narrow class is $S/2-1/4$
(Section~\ref{sec:E.1}). Thus for $k_0\ge1$ the quantile set of
$\mathcal F_{\le k_0}$ strictly contains that of the narrow class, so the
exact count for the narrow class does not apply. Our asymptotic comparisons
use the full set of realizable values in each of the three classes.
An arbitrary nonempty subclass may have only one quantile.

\paragraph{From covers to summaries.}
In each of the above classes the half-mass block count is $P=\lceil Mu\rceil$.
Set $q=P/M$. The separation bound in Section~\ref{sec:A.4} gives a
one-to-one correspondence between $P$ and $u$. The bound for the full
cover in Section~\ref{sec:A.3} gives $C-Y\in[e_-,e_+]$, where
\[
 e_-=\log(1-1.61/M),\qquad e_+=\log(1+8/M),\qquad
 \eta=e_+-e_-<14/M.
\]
Write $Z=\mathrm{id}$ if the encoder observes the full realization and
$Z=P$ if it sees only the block count. Among deterministic encoders using
at most $n$ messages, let $E_n^Z$ denote the optimal worst-case absolute
error in predicting $C$. Let $L_Z(h)$ be the minimum number of messages
needed to reserve sufficient capacity within a factor of $2^h$ of the
actual optimum, and set $I_Z(h)=\lceil\log L_Z(h)\rceil$.
For each message, the optimal prediction is the midpoint between the
extreme costs, and the smallest safe capacity is the maximum value of $K$.
Thus a capacity overhead of $h$ bits is equivalent to a prediction
tolerance of $h/2$ bits. For $h>\eta$ and every positive integer $n$,
\begin{equation}\tag{B1}\label{eq:B1}
 \begin{gathered}
 \nu(h+\eta)\le L_{\mathrm{id}}(h)\le L_P(h)\le\nu(h-\eta),\\[3pt]
 \boxed{\ d_n-\eta\le 2E_n^{\mathrm{id}}\le 2E_n^P\le d_n+\eta.\ }
 \end{gathered}
\end{equation}
Indeed, for any encoding, the range of $Y$ within a message class differs
from the actual cost range by at most $\eta$. Conversely, assign each
point of $\mathcal Y$ to the first covering interval containing it, in
order from left to right. This encoding uses only $P$. For a bin $[l,r]$, predict the
midpoint of $[l+e_-,r+e_+]$ or reserve the integer capacity
$\lfloor2^{r+e_+}\rfloor$. This proves~\eqref{eq:B1}, whose second line
is~\eqref{eq:9}. Approximating the cost by $m+\log(2+q)$ gives the
uniform error $O(1/\sqrt M)$ of Section~\ref{sec:D.2.1}. Accounting for
the permits saved by replacing rectangles in batches reduces the error
to $O(1/M)$.

\subsection{Approximation by a full interval in the broad class}\label{sec:B.2}

For $\mathcal F$, let
\[
 D_{\mathcal F}=\log\frac{2+cS/2}{2+c\,2S/(3S+1)}.
\]
Then for every $n\ge1$,
\begin{equation}\tag{B2}\label{eq:B2}
 \frac{D_{\mathcal F}}{2n}-\frac{\eta+1/S}{2}
 \le E_n^Z\le \frac{D_{\mathcal F}}{2n}+\frac{\eta}{2}.
\end{equation}
Consequently $E_n^Z=(m/2-5-\log(8/3))/(2n)+O(1/S)$, uniformly in $n$.

\begin{proof}
In $\mathcal W$ the largest weight is at most $3S+1$, and the first
half of the sorted list carries at least half the mass. Thus
$2S/(3S+1)\le u\le S/2$. We construct a sequence of realizable values
that includes both endpoints and has consecutive gaps of at most $1/S$
in the $Y$ coordinate.

For $u\le1$, let the largest weight range over $B=2S,\ldots,3S+1$ and divide
$4S-B$ as evenly as possible among the remaining positive integer weights.
This gives $u=2S/B$ with consecutive gaps of at most $1/(2S)$.
Here $Y'(u)\le1/(2\ln2)$. For each $2\le j\le S/2$, take
$B=\lfloor2S/j\rfloor$ as the $j$th weight. For $v=1,\ldots,B$, choose
the first $j-1$ weights so that each is at least $B$ and their sum is $2S-v$.
Choose the last $S-j$ weights in the range $1$ to $B$ with sum $2S-B+v$.
The first choice is possible since $jB\le2S$, and the second since
$4\le B\le S$ and $S-j\ge S/2$. This realizes $u=j-1+v/B$.
If we include the right endpoint of the preceding layer, consecutive values
of $u$ are spaced $1/B$ apart.

For $u\ge j-1$, dividing the numerator and denominator by $c$ gives
\[
 Y'(u)=\frac{c}{(2+cu)\ln2}
      =\frac{1}{(2/c+u)\ln2}
      \le\frac{1}{(j+1)\ln2}.
\]
Since $\lfloor x\rfloor\ge4x/5$ for $x\ge4$, we have $B\ge8S/(5j)$.
Hence the gaps between consecutive logarithmic coordinates are at most
$1/(B(j+1)\ln2)<1/S$.

Partitioning the interval between the extreme coordinates into equal
parts gives $d_n\le D_{\mathcal F}/n$. Conversely, extending each covering
interval by $1/(2S)$ at both ends covers the entire interval, so
$d_n\ge D_{\mathcal F}/n-1/S$. Substitution into~\eqref{eq:B1} proves
the claim.
\end{proof}

\subsection{Metric entropy of the half-mass quantile}\label{sec:B.3}

\phantomsection\label{thm:B}
\begin{theoremB}[Half-mass quantiles of integer weights]
Let $S\ge4$ be even and $15/16\le c\le1$. Use the logarithmic
coordinate and the covering number defined in
Section~\ref{sec:B.1}. Write $[x]_+=\max(x,0)$ and set
\[
 \rho=\begin{cases}
 0,&\mathcal W,\\
 1/3,&\mathcal W_*\ \text{or}\ \mathcal W_{\le k_0},
 \end{cases}
 \qquad \theta=1+\rho,\qquad H=S^{2/\theta}.
\]
For $1/S^2\le s\le1$,
\begin{equation}\tag{B3}\label{eq:B3}
 \boxed{\quad
 s\nu(s)=
 \left[A-\rho\log(1/s)-\bigl[\log(1/(sS))\bigr]_+\right]_++O(1).
 \quad}
\end{equation}
With $J=s^{-\rho}$ and $V=\min(S,sS^2)$, the right-hand side can also be
written as $[\log(V/J)]_++O(1)$. For $s\ge1$ we have
$s\nu(s)\ge A-O(1)$. This last bound is one-sided, since $\nu(s)\ge1$
even for arbitrarily large $s$. The constants are uniform in $S,c,s$.
For $\mathcal W_{\le k_0}$ they may depend on the fixed integer $k_0$.
We retain this convention in all subsequent asymptotic estimates for this
class.
\end{theoremB}

The theorem uses only the constraints on the integer weights. The key
observation is that when at most a fixed number of weights can equal $1$,
the excess of the first $j$ weights over half the total mass is at most $2j+O(1)$.
Thus for small $j$ the points in each layer lie near its right endpoint.
We bound the length needed to cover these layers and then estimate the
total length of the gaps a cover can leave in the remaining layers.

\begin{proof}
\textbf{Upper bound.}
In layer $j\ge2$ we have $(j-1)B<2S$, with at most $B$ values of $t$
for each $B$. Thus the layer has $O((S/j)^2)$ points. If $V<S$, using a
separate interval for each point in a layer with $j>V$ requires a total length of
$O(sS^2/V)=O(1)$. For the middle layers $J\le j\le V$, cover the full
span of these layers by intervals of length
$s$. Their total length is at most $[\log(V/J)]_++O(1)$. Rounding the
number of intervals up adds less than $s$ to this length. Layer $1$ itself
has bounded logarithmic diameter.

In $\mathcal W_*$, all but at most one of the last $S-j$ weights are at
least $2$. In $\mathcal W_{\le k_0}$ there are at most $k_0$ exceptions.
Taking $\kappa=1$ and $\kappa=k_0$, respectively, gives
\[
 2S-t=\sum_{i>j}a_i\ge2(S-j)-\kappa,\qquad t\le2j+\kappa.
\]
For $2\le j<J$, split the denominators at $D=(js)^{-1/2}$. The small
denominators $B\le D$ give $O(jD)$ points. For larger denominators,
$j-u=t/B\le(2j+\kappa)/D$. By the derivative bound in
Section~\ref{sec:B.2}, the distance to the right endpoint of the layer
in the $Y$ coordinate is $O(1/D)$, so $O(1+1/(sD))$ intervals suffice.
Together these bounds give $O(\sqrt{j/s})$ intervals for the layer.
The total length needed to cover the layers with small $j$ is
\[
 O\left(\sqrt s\sum_{j<J}\sqrt j\right)=O(\sqrt s\,J^{3/2})=O(1),
\]
where the last step uses $J=s^{-1/3}$. If $J>V$, counting some layers in
both the first and last ranges only increases the upper bound.
For the broad class $J=1$, so there are no small layers to estimate.

\medskip
\noindent\textbf{Rational points for the lower bound.}
Consider the range
\[
 \max(6,\lceil J\rceil)\le j\le\min(\lfloor S/3\rfloor,\lfloor V\rfloor).
\]
If the range is empty, $[\log(V/J)]_+$ is bounded by a constant and
nonnegativity gives the desired lower bound. Otherwise, set
\[
 N_j=\begin{cases}
 \lfloor2S/j\rfloor,&\mathcal W,\\
 \min(j,\lfloor2S/j\rfloor),&\mathcal W_*\ \text{or}\ \mathcal W_{\le k_0}.
 \end{cases}
\]
In these layers $N_j\ge6$. For $4\le B\le N_j$ and $1\le v\le B$, set
the $j$th weight equal to $B$ and choose the first $j-1$ weights to be at
least $B$ each, with sum $2S-v$. This is possible because $jB\le2S$.
Distribute the remaining mass $2S-B+v$ among the last $S-j$ weights.
\begin{itemize}
\item In $\mathcal W$, choose each tail weight between $1$ and $B$.
Feasibility follows as in Section~\ref{sec:B.2}.
\item In $\mathcal W_*$, fix $n_0=1$ and choose the other $S-j-1$ tail
weights between $2$ and $B$, with sum $2S-B+v-1$. This sum is at least
$2(S-j-1)$ because $B\le j$. It is at most $B(S-j-1)$ because $B\ge4$,
$j\le S/3$, and $S\ge18$.
\item In $\mathcal W_{\le k_0}$, choose all tail weights between $2$ and
$B$. Indeed,
\[
 2(S-j)\le 2S-B+v\le 2S\le B(S-j),
\]
where the leftmost inequality uses $B\le j$ and the rightmost uses
$j\le S/3$ and $B\ge4$. Thus the lower bound uses only vectors with all
weights at least $2$, covering the case $k_0=0$ as well.
\end{itemize}
In each allocation, start at the lower bounds and increase the entries one
unit at a time until the specified integer sum is attained. Sorting the
prefix and tail separately in nonincreasing order realizes $u=j-1+v/B$.

The left endpoint $j-1$ is also realizable. More generally, for an integer
$1\le i<S/2$, divide $2S$ as evenly as possible among $i$ entries and
another $2S$ as evenly as possible among the remaining $S-i$ entries.
Each entry in the first group is at least $4$, and each entry in the second
lies between $2$ and $4$. This works for $\mathcal W$ and $\mathcal W_{\le k_0}$. For
$\mathcal W_*$, set $n_0=1$ and divide $2S-1$ as evenly as possible among
the remaining $S-i-1$ tail entries, each of which then lies between $2$ and
$4$. These vectors also serve as witnesses for the lower bound on the
number of messages at integer overhead in Section~\ref{sec:7.2}.
Take $i=j-1$ and rewrite positive fractions with denominators $1,2,3$
using denominators $4$ or $6$. This realizes every rational point in
$j-1+[0,1]$ with denominator at most $N_j$.

\medskip
\noindent\textbf{Bounding the gaps a cover can leave between rational points.}
The following one-dimensional estimate is related to the Farey gap bounds
of Kargaev and Zhigljavsky~\cite[eqs.~(17)--(19)]{ref14}. We give a
self-contained proof. Consider at most $k$ pairwise disjoint open intervals
in $[0,1]$, none of which contains a rational point with denominator at most $N$.
Their total length is $O(\sqrt{k}/N)$.

The case $k=0$ is immediate. For any $x\in[0,1]$, put the fractional parts
of $0,x,\ldots,Nx$ into $N$ equal subintervals. Two lie in the same
subinterval. Subtracting yields integers $1\le d\le N$ and $0\le p\le d$
such that $|x-p/d|\le1/(dN)$. Put $D=\lceil\sqrt{k}\rceil$.
The neighborhoods of the approximating rationals with $d\le D$ have total
length at most $\sum_{d\le D}2(d+1)/(dN)\le4D/N$. Any point of a gap outside
these neighborhoods must lie within $1/(DN)$ of an endpoint of the gap,
since the approximating rational lies outside it. These parts have total length at most
$2k/(DN)$. Adding the bounds proves the estimate.

Cover the entire finite set greedily. At each step start at the leftmost
uncovered point and extend an interval of length $s$ to the right. Any
interval covering this point can be shifted to the right until its left
endpoint coincides with the point, without losing any point still to be
covered. Thus the greedy cover is optimal. Its left endpoints are more than $s$ apart.
Layer $j$ has logarithmic length $O(1/j)$, so it meets at most
$2+O(1/(js))$ covering intervals. This leaves at most $3+O(1/(js))$
open gaps in the layer. Apply the preceding estimate in the $u$ coordinate
and multiply by the derivative bound $O(1/j)$. The total logarithmic
length of the gaps in layer $j$ is bounded by
\[
 O\left(\frac{1}{jN_j}+\frac{1}{\sqrt{s}\,j^{3/2}N_j}\right).
\]
For $\mathcal W$, we have $1/N_j=O(j/S)$, so summing gives
\[
 O\!\left(\frac VS+\frac{\sqrt V}{S\sqrt s}\right)=O(1).
\]
For the other two sets, use $1/N_j=O(j/S+1/j)$. The additional sum is
\[
 O\!\left(\frac1J+\frac{1}{\sqrt s\,J^{3/2}}\right)=O(1).
\]
The selected layers are contiguous and have total logarithmic length at least
$[\log(V/J)]_+-O(1)$. Subtracting the total length of the gaps gives the lower bound
in~\eqref{eq:B3}. For $s\ge1$, the same gap estimate with $J=1,V=S$
gives the stated one-sided lower bound. In particular, for $S=4,16$ the
selected range of layers is empty, and $[\log(V/J)]_+\le\log S\le4$,
which is still within the uniform additive bound.
\end{proof}

\subsection{Accuracy as a function of the number of messages}\label{sec:B.4}

For each of the three weight sets in \hyperref[thm:B]{Theorem~B}, first take $D_n=nd_n$.
In the applications to $\mathcal F,\mathcal F_*,\mathcal F_{\le k_0}$
we may also take $D_n=2nE_n^Z$ for $Z\in\{\mathrm{id},P\}$.
The same additive estimate holds for both choices. For $1\le n\le H$,
put $B_n=\log(H/n)$. Then
\begin{equation}\tag{B4}\label{eq:B4}
 \boxed{
 D_n=
 \begin{cases}
 A-\rho\log(1+n/A)+O(1),&1\le n\le AS,\\
 \theta\,[B_n+\log(1+B_n)]+O(1),&AS<n\le H.
 \end{cases}}
\end{equation}
Intersect each range with $[1,H]$. The remainder is uniform in $S\ge4$
and $1\le n\le H$. For cost prediction, the $O(1)$
term applies to $2nE_n^Z$, so the additive remainder in the worst-case
prediction error itself is $O(1/n)$. When the error is very small, this
additive bound gives no corresponding relative error guarantee.

\begin{proof}
Set $z=nd_n$. In the permit cover model, $n\eta\le14H/M=O(1)$, so
by~\eqref{eq:B1} it suffices to prove the estimate for $z$. The greedy
cover and the definition of the minimum length give $\nu(d_n)\le n$ and
$\nu(s)>n$ for every $0\le s<d_n$. When $1/S^2<d_n\le1$, apply
\eqref{eq:B3} both at $d_n$ and as $s$ approaches $d_n$ from below.
This shows that $z$ differs from the corresponding leading term by $O(1)$.
The argument requires no continuity of $\nu$.

If $d_n>1$, the lower bound for long intervals in Section~\ref{sec:B.3}
and an equal subdivision of the interval between the extreme coordinates
give $A-O(1)\le z\le A+O(1)$ and $n=O(A)$. If $1/S<d_n\le1$, then
$z=A-\rho\log(1/d_n)+O(1)$, so in particular
$(1-\rho)A-O(1)\le z\le A+O(1)$. In this case $n\ge z$ and, for all
sufficiently large $S$, $\log(n/z)=\log(1+n/A)+O(1)$.
Substituting $d_n=z/n$ gives the first line.

If $1/S^2<d_n\le1/S$, then
\[
 z=\theta[B_n+\log z]_++O(1).
\]
Here $n\ge\nu(1/S)=(1-\rho)AS+O(S)$. If $B_n$ exceeds a sufficiently
large constant, applying~\eqref{eq:B3} at $s=1/n$ gives
$\nu(1/n)/n=\theta B_n+O(1)>1$. Thus $z>1$, whence
$z\ge\theta B_n-O(1)$. On the other hand,
$z\le\theta B_n+\theta\log^+ z+O(1)$ implies $z=O(1+B_n)$.
Substitution now gives the second line. For bounded $B_n$, the same upper
bound gives $z=O(1)$, which suffices. If $d_n\le1/S^2$, then $z\le1$.
Since $n\ge\nu(1/S)>S$ for sufficiently large $S$ and $n\le H\le S^2$,
we have $1/S^2\le1/n\le1/S$. Testing again at $s=1/n$ gives $B_n=O(1)$.

Finally, the transition occurs at $\nu(1/S)=(1-\rho)AS+O(S)$. If this
differs from $AS$, every $n$ between the two satisfies $n\asymp AS$. There
$B_n=(2/\theta-1)A-\log A+O(1)$ and $\log(1+B_n)=\log A+O(1)$.
Both lines therefore equal $(1-\rho)A+O(1)$, so we may use $AS$ as the
common breakpoint. Here $\log^+x=\max(0,\log x)$. For the finitely many
small values of $S$ for which estimates such as $\nu(1/S)>S$ may fail,
we have $n\le H\le S^2$ and $d_n\le\log(1+S/4)$, so both leading
terms and $nd_n$ are uniformly bounded and can be absorbed into the
remainder.
\end{proof}

\subsubsection*{A given number of summary bits}
In the permit cover model take $n=2^b\le S$, with $b$ a nonnegative
integer. Since $\log(1+2^b/A)=[b-\log A]_++O(1)$, we obtain
\begin{equation}\tag{B5}\label{eq:B5}
 2^{b+1} E_{2^b}^Z
 =A-\rho[\,b-\log A\,]_++O(1).
\end{equation}
Taking $\mathcal F$ and $\mathcal F_*$ gives~\eqref{eq:11}. If
$b/A\to\alpha\in(0,1]$, then for either $\mathcal G=\mathcal F_*$ or
$\mathcal G=\mathcal F_{\le k_0}$,
\[
 \frac{E_{2^b}^Z(\mathcal G)}{E_{2^b}^Z(\mathcal F)}
 \longrightarrow 1-\frac{\alpha}{3}.
\]
In particular, when $b=A$, equivalently $n=S$, the error in each restricted class is
asymptotically two-thirds of that in the broad class. The coefficient $1/3$
comes from the constraint on the tail weights and the construction of
realizable rational points in Section~\ref{sec:B.3}. The upper bound
requires $\sqrt s\,J^{3/2}$ to remain bounded and the lower bound requires
$1/(\sqrt s\,J^{3/2})$ to remain bounded. Both conditions hold at
$J=s^{-1/3}$. This accuracy scale is consistent with the message count
for positive integer capacity overhead in Section~\ref{sec:7.2}.

\subsection{Real-valued capacity overhead and the number of realizable block counts}\label{sec:B.5}

\paragraph{Number of distinct values of $P$.}
In the broad class each layer $j\ge2$ has $O(S^2/j^2)$ points, giving
$O(S^2)$ points in total. In the other two classes we also have
$t\le2j+\kappa$, so each such layer has
$O((S/j)(2j+\kappa+1))=O(S)$ points. Split the sum at $j=\sqrt S$,
using $O(S)$ in the first range and $O(S^2/j^2)$ in the second. This
gives $O(S^{3/2})$ points in total. Layer $1$ has at most $S+2$ points
in the broad class, at most $4$ in the narrow class, and at most $3+k_0$
in $\mathcal F_{\le k_0}$.

For a matching lower bound, take $s=c_0/H$ in~\eqref{eq:B3}, with
$c_0>1$ a sufficiently large constant. For sufficiently large $S$ the
leading term is $\theta\log c_0$, which can be made to dominate the
uniform remainder. Hence $\nu(c_0/H)\ge c_1H$ for some $c_1>0$
independent of $S$. One interval per point always suffices, and $P$ and
$u$ are in one-to-one correspondence. Thus the number of distinct values
of $P$ is $\Theta(S^2)$ in $\mathcal F$ and $\Theta(S^{3/2})$ in both
$\mathcal F_*$ and $\mathcal F_{\le k_0}$.

\paragraph{Real-valued capacity overhead.}
Put $V_h=\min(S,hS^2)$ and $J_h=h^{-\rho}$. For $1/S^2\le h\le1$,
combining~\eqref{eq:B1} and~\eqref{eq:B3} gives
\begin{equation}\tag{B6}\label{eq:B6}
 hL_Z(h)=[\log(V_h/J_h)]_++O(1).
\end{equation}
If $h$ is within a constant factor of $1/S^2$, the inequality
$\eta<14/M<1/S^2$ shows that sending a separate message for each $P$ suffices.
The point count above gives $hL_Z(h)=O(1)$, and the leading term on the right is
also bounded. For the remaining values of $h$, take $s=h\pm\eta$ in
\eqref{eq:B3}. If $s$ is slightly above $1$, use equal subdivisions
of the interval between the extreme coordinates and the lower bound in
Section~\ref{sec:B.3}. The ratio $s/h$ lies between fixed positive
constants, so the leading term changes by only $O(1)$. To replace
$s\nu(s)$ by $h\nu(s)$, use $s\nu(s)=O(1+\log(hS^2))$ and
$\eta=O(1/S^2)$. The additional error is
$O((1+\log(hS^2))/(hS^2))=O(1)$.

\paragraph{Resolution threshold.}
For $14/M\le h\le15/M$, the separation result in Section~\ref{sec:A.4}
gives the exact equality $L_Z(h)=\#\{P\}$, where the right-hand side is
the number of distinct realizable block counts. Thus the minimum lengths
of fixed-length summaries, in bits, are
\[
\begin{aligned}
 I_Z(h;\mathcal F)&=m+O(1),\\
 I_Z(h;\mathcal G)&=3m/4+O(1)
 \qquad(\mathcal G=\mathcal F_*\ \text{or}\ \mathcal F_{\le k_0}).
\end{aligned}
\]
This is the range of overheads for which we have proved exact resolution.
Whether the constants $14$ and $15$ are optimal remains open. The argument
does not extend to $h=0$. The number of realizable block counts has the same
asymptotic order in both restricted classes. Exact enumeration still depends
on the realizability conditions of each class.

\section{Exact enumeration of realizable block counts}\label{sec:C}

We count the possible values of $P$, the minimum number of blocks needed
to meet the half-mass quota for the rare group. The exact counts below
apply only to $\mathcal F$ and $\mathcal F_*$. For overheads in the
range specified by~\eqref{eq:12}, these counts also give the minimum
number of messages. Counting distinct optimal costs would additionally
require knowing how many costs correspond to each $P$.

\subsection{Results at depth 48}\label{sec:C.1}

Let $M=2^m$, $S=2^{m/2-4}$, and $m=4k\ge12$. Write $\mathcal P$ for the
set of all possible values of $P$ in a given class. At $m=48$ we have
$S=1{,}048{,}576$.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Class & $\#\mathcal P$ &
\shortstack[r]{Minimum bits in a fixed-length\\summary reporting $P$ exactly}\\
\midrule
$\mathcal F$   & 1,169,739,633,235 & 41\\
$\mathcal F_*$ & 3,488,803,343     & 32\\
\bottomrule
\end{tabular}
\end{center}
The summary length in bits is $\lceil\log_2\#\mathcal P\rceil$.
Realizations with the same $P$ contribute only once. All computations
use integer arithmetic, avoiding floating-point comparisons of nearly
equal weight ratios.

\subsection{From integer allocations to rational numbers}\label{sec:C.2}

By the weight realization lemma in Section~\ref{sec:5.1}, the weight
vectors in $\mathcal F$ are exactly the ordered decompositions of $4S$
into $S$ positive integers. The class $\mathcal F_*$ also requires the
entry at index $0$ to be the unique minimum. When counting realizable
values of $P$ in the narrow class, we can check this extra condition
after sorting. The smallest entry must be strictly less than the second
smallest, and we can always restore it to index $0$.
Sort the weights in nonincreasing order. Let $j$ be the
first index at which the cumulative weight reaches or exceeds $2S$, let
$B$ be the weight at that index, and let $v$ be the shortfall just
before adding that weight. Each weight corresponds to $M$ equally weighted blocks,
so
\[
 1\le j\le S/2,\quad 1\le v\le B,\quad
 u=j-1+v/B,\qquad P=\lceil Mu\rceil.
\]
The bound $j\le S/2$ follows because the largest half of the weights
carry at least half the mass. Every denominator is at most $3S+1$.
Distinct realizable values differ by at least $1/(3S+1)^2>1/M$, since
$M=256S^2$. Thus counting distinct values of $P$ is equivalent to
counting distinct values of $u$.

\paragraph{The case $u\le1$.}
Here $j=1$ and $v=2S$. In $\mathcal F$ the largest entry $B$ can take
every integer value from $2S$ to $3S+1$. In $\mathcal F_*$ it can take
every value from $2S$ to $2S+3$. In the narrow class, set
the minimum to $1$ and require all other entries to be at least $2$.
In each class, distribute the remaining mass as evenly as possible over
the entries still to be assigned. This gives $S+2$ and $4$ values,
respectively.

\paragraph{The case $u>1$.}
Write $u=N/\delta$ in lowest terms. Put $j=\lceil u\rceil$,
$r'=N-(j-1)\delta$, and $p=\delta-r'$, so $1\le r'\le\delta$.
Every unreduced representation has $B=\ell\delta$ and
$v=\ell r'$ for a positive integer $\ell$. The last $S-j$ entries have
total weight $W=2S-\ell p$. The first $j-1$ entries can all be chosen
at least as large as $B$ if and only if $\ell N\le2S$.
The table gives the remaining conditions.
\begin{center}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Class & Necessary and sufficient condition for allocating the tail\\
\midrule
$\mathcal F$ & $S-j\le W\le(S-j)B$\\[3pt]
$\mathcal F_*$ & For some integer $1\le z\le3$ with $z<B$,\\[-1pt]
& $z+(z+1)(S-j-1)\le W\le z+B(S-j-1)$\\
\bottomrule
\end{tabularx}
\end{center}
In the second row $z$ is the unique minimum, which is at most $3$ since
the mean is $4$. For either row, all integer sums between the bounds
can be reached by unit increments. Sort the prefix and tail separately
to complete the allocation.

\subsection{Splitting the count by reduced denominator}\label{sec:C.3}

\subsubsection{Simplification for large denominators}\label{sec:C.3.1}

Set the denominator threshold $\delta_0=4$ for $\mathcal F$ and
$\delta_0=5$ for $\mathcal F_*$. When $\delta\ge\delta_0$, it suffices
to test $\ell=1$. The exact conditions are
\[
 \delta<N\le 2S,\quad \gcd(N,\delta)=1,\quad
 p=j\delta-N\le
 \begin{cases}
 S+j,&\mathcal F,\\
 2j+1,&\mathcal F_*.
 \end{cases}
\]
Necessity follows from the constraint on the prefix mass and the lower
bound on the tail sum, since reducing the fraction increases neither
the numerator nor the excess. Conversely, $\delta\ge4$ and $N\le2S$ force
$j\le S/2$. In $\mathcal F$ the upper bound on the tail sum is equivalent
to $2S+N\le S\delta$, which holds automatically. In $\mathcal F_*$ take
$z=1$. The upper bound becomes $2S+N-1\le(S-1)\delta$, which follows
from $S\ge4$ and $\delta\ge5$.

\subsubsection{Avoiding duplicate counts for small denominators}\label{sec:C.3.2}

When $\delta<\delta_0$, it suffices to check
$1\le\ell\le\lceil\delta_0/\delta\rceil$. If a larger multiplier works,
reducing it to $\lceil\delta_0/\delta\rceil$ preserves the prefix mass
constraint and the lower bound on the tail sum. The upper bound on the
tail sum follows from the calculation in
Section~\ref{sec:C.3.1} with $B=\ell\delta\ge\delta_0$ and $\ell N\le2S$.
For $\mathcal F_*$ we may switch to $z=1$ at this step.

For fixed $\delta,r',\ell$, the tail sum $W=2S-\ell(\delta-r')$ is constant. The conditions
in Section~\ref{sec:C.2} are linear inequalities in $j$. Intersecting
them with $2\le j\le S/2$ gives an integer interval, one for each admissible
$z$ in the narrow class. For a given pair $(\delta,r')$, it suffices
to count the integers in the union of all resulting intervals.
Since $r'/\delta$ is in lowest terms, distinct triples
$(\delta,r',j)$ give distinct values.

\subsection{An efficient algorithm for large denominators}\label{sec:C.4}

Write $\Phi(t)=\sum_{i=1}^t\varphi(i)$, where $\varphi$ is Euler's
totient function with $\varphi(1)=1$. We use the finite identity
\[
 \mathbf1_{\gcd(x,y)=1}=\sum_{d\mid x,\,d\mid y}\mu(d),
\]
where $\mu$ is the M\"obius function. The identity follows by
inclusion--exclusion over the common prime factors.

\subsubsection{The broad class}\label{sec:C.4.1}

First count all coprime pairs with $1\le\delta<N\le2S$. There are
$\Phi(2S)-1$ such pairs. The denominators $\delta=1,2,3$ contribute
$2S-1$, $S-1$, and $2S-\lfloor2S/3\rfloor-2$ pairs, respectively.
Remove these $5S-\lfloor2S/3\rfloor-4$ pairs.

We must also remove pairs with $p>S+j$. Since $p<\delta$, these pairs
have $\delta>S$ and hence $j=2$. Set $x=N-\delta\ge1$.
The exclusion condition becomes $N>S+2+2x$. To count coprime pairs
satisfying this condition by inclusion--exclusion, for each positive
integer $d$ put
\[
 w_d=\lfloor2S/d\rfloor-\lfloor(S+2)/d\rfloor,
 \qquad z_d=\lfloor w_d/2\rfloor.
\]
Writing $x=di$, we find that $(w_d-2i)_+$ of the eligible values of $N$
are multiples of $d$. Summing over $i\ge1$ gives $z_d(w_d-z_d-1)$.
The number of pairs to subtract is therefore
$\sum_{d\le(S-3)/2}\mu(d)z_d(w_d-z_d-1)$.

\subsubsection{The narrow class}\label{sec:C.4.2}

For each $j=2,\ldots,S/2$, put $R=\lfloor2S/j\rfloor$ and $H_j=2j+1$.
For $5\le\delta\le R$, the only conditions are
$1\le p\le\min(\delta-1,H_j)$ and $\gcd(p,\delta)=1$.
This range is empty if $R<5$. If $R\ge5$ and $H_j\ge R-1$, the count
is $\Phi(R)-\Phi(4)$. If $H_j<R-1$, first use inclusion--exclusion
to count coprime pairs in the rectangle $1\le p\le H_j,1\le\delta\le R$.
Then remove pairs with $\delta\le p$ and the remaining pairs with
$\delta<5$. This yields
\[
 \sum_{d=1}^{H_j}\mu(d)\lfloor H_j/d\rfloor\lfloor R/d\rfloor
 -\Phi(H_j)-\Phi(4)+1.
\]
For $\delta>R$, the conditions $\delta\ge5$ and $\gcd(p,\delta)=1$
still apply. It suffices to enumerate
\[
 \begin{gathered}
 \delta\le\min\left(\left\lfloor\frac{2S+H_j}{j}\right\rfloor,
 \left\lfloor\frac{2S-1}{j-1}\right\rfloor\right),\\
 j\delta-2S\le p\le\min(\delta-1,H_j).
 \end{gathered}
\]
Since $H_j=2j+1$, we need to check at most three additional
denominators for each $j$. The program also checks coprimality for each candidate.

\subsection{Verification of the counts}\label{sec:C.5}

For $S=4,16,64,256$, the counting program
\texttt{checks/count\_blocks.py} directly enumerates the unreduced triples
$(j,B,v)$. It classifies values by their reduced denominators, removes
duplicate values of $P$, and checks the contributions from layer $1$,
small denominators, and large denominators separately. For $S=4,16$ it
also enumerates unordered partitions of $4S$ into $S$ positive integers
and computes the half-mass quantile of each partition directly.
The two methods give the same set of quantiles. At depth $48$ the integer algorithm
of Sections~\ref{sec:C.3}--\ref{sec:C.4} gives the following counts for
the three contributions.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Class & Layer $1$ &
\shortstack[r]{Small denominators\\in later layers} &
\shortstack[r]{Large denominators\\in later layers}\\
\midrule
$\mathcal F$   & 1,048,578 & 1,747,623 & 1,169,736,837,034\\
$\mathcal F_*$ & 4         & 2,796,196 & 3,486,007,143\\
\bottomrule
\end{tabular}
\end{center}

\section{Integer capacity overhead and counting under column quotas}\label{sec:D}

Throughout this appendix, take $\varepsilon=1/2$ and $M=2^m$. By
Proposition~\ref{prop:1}, several realizations can share a message if and
only if the ratio of the largest to the smallest value of $K$ among them
is at most $2^h$. Equivalently, a single prediction of the logarithmic
cost must have worst-case absolute error at most $h/2$ on this set.
We can assign messages using a cover by closed intervals, with a fixed
rule for choosing a bin at a shared endpoint.

\subsection{Why column quotas give a denominator of \texorpdfstring{$h+1$}{h+1}}\label{sec:D.1}

\subsubsection{The cost depends only on the row function}\label{sec:D.1.1}

The function $g$ is constant on each column, so the column quotas depend
only on $f$. Under either joint law the row function must have the form
$f=\mathbf1_{\{x_a\in S_1\}}$ for a two-element set $S_1$ of digits.
When $S_1=\{0,1\}$ or $S_1=\{2,3\}$, we say that the row function
\emph{groups by the high bit}. Interchanging the two row output labels
preserves the quotas. Let $K(a)$ denote
the optimal number of permits for such a grouping. For $a\ge2$,
\begin{equation}\tag{D1}\label{eq:D1}
 M_a+M/2\le K(a)\le M_a+2M,\qquad M_a=2^{m+a-1}.
\end{equation}

\paragraph{Upper bound.}
Retain all cells for which the first advance occurs at position~$1$.
Partitioning them by the first row digit and the common high bit string
thereafter takes $2M$ rectangles. Each column already retains half its
partners, all with the same high bit as the column at position~$a$.
Add all $M_a$ blocks of $W_a$ to retain every partner with the opposite
high bit. Since the group with the same high bit is no larger than the
full column, both quotas are met.

\paragraph{A short proof of the lower bound.}
Set $w=2^{m-a}$. Each block of the flip layer $W_a$ contains the entire
group of partners with the opposite high bit for some column. Every block
must therefore be met, and a safe rectangle meets at most one block in
the layer. By Section~\ref{sec:3.2}, a rectangle meeting a block has
either its entire row set or its entire column set confined to that block.
Here and below, parity refers to the digit at position~$a$. Give a set of
retained cells the score
\[
 \begin{aligned}
 \Phi={}&\#\{\text{even columns retaining at least one even row partner}\}\\
       &+\frac2M\#\{\text{retained cells in odd columns}\}.
 \end{aligned}
\]
The score of a union is at most the sum of the scores of its parts.

\begin{itemize}
\item Each even column has $M-w$ partners with the same high bit.
Only $M/2-w$ of them are odd rows, since all $w$ partners with the opposite
high bit are odd rows. Retaining half the group with the same high bit
therefore requires retaining at least one even row partner. Each odd
column retains at least $M/2$ cells. Thus any feasible cover scores at
least $M^2$.
\item Select $M_a$ rectangles in the cover meeting the $M_a$ different
blocks, one per block. A rectangle confined to the columns of its block uses
at most $w$ columns, all even. A rectangle confined to the rows of its block uses
at most $w$ rows, all odd, and each row has only $M/2$ partners in odd
columns. Either type scores at most $w$ per rectangle, for a total of
at most $M^2/2$.
\item Consider any remaining rectangle. If it has at most $M/2$ rows,
each column scores at most one point, and there are at most $M$ columns.
If it has more than $M/2$ rows, each even column it meets has more than
$M/2$ cells in the rectangle. Assigning $2/M$ points to each such cell
would give the column more than one point, whereas its actual score is
at most one. Odd columns score exactly $2/M$ per cell. Thus for either parity
we obtain an upper bound by counting $2/M$ per cell. Since the area is at
most $M^2/4+M/2\le M^2/2$, this again gives at most $M$ points.
\end{itemize}
After accounting for the selected rectangles, at least $M/2$ more are
therefore needed. This proves~\eqref{eq:D1}.

\subsubsection{Assigning positions to bins}\label{sec:D.1.2}

Let $h\ge2$ be an integer. For any $h+1$ consecutive positions starting
at $a\ge2$, grouping by the high bit gives
\[
 M_a+M/2\le K\le 2^h M_a+2M\le 2^h(M_a+M/2).
\]
Thus one message suffices. If two positions are at least $h+1$ apart,
the lower bound at the later position exceeds $2^h$ times the upper bound
at the earlier position by at least
\[
 2^{h+1}M_a+M/2-2^h(M_a+2M)
 =2^h(M_a-2M)+M/2>0.
\]
The two positions cannot share a message. The argument does not
require $K(a)$ to be strictly increasing in $a$. If the feasible
positions form a run of $l$ consecutive positions starting at
position~$2$ or later, the minimum number of messages is
$\lceil l/(h+1)\rceil$.

\subsubsection{Feasible positions under the rare law}\label{sec:D.1.3}

Take $m\ge5$ and $2r\le m-2$. Given a full column $y$, put $b=y_a$.
Let $\alpha_b$ count the digits outside $S_1$ among the two row digits
with the same high bit as $b$, and let $\beta_b$ count those outside
$S_1$ among the digits $b-1,b$, with subtraction modulo $4$. Then
\[
 w_b=\Pr(f=0\mid Y=y)=(1-2^{1-a})\alpha_b/2+2^{1-a}\beta_b/2.
\]
Indeed, the conditional probability that the addresses agree at all
earlier positions is $2^{1-a}$. Each column with $g=1$ has a positive
certificate defining a cylinder of mass at least $4^{-r}$ throughout
which the column output is one. We use one such cylinder at a time to
avoid double counting when cylinders overlap.

If $a=1$, the average conditional probability on any such cylinder contributing
positive mass to the rare group is at least $1/2$. The probability of the rare
event is then at least $4^{-r}/2>2^{-m}$. If $a\ge2$ and $S_1$ meets both high
bit classes, we have $\alpha_b=1$ for every digit, giving $w_b\ge1/4$. Since
the column marginal is $1/4$, the probability of the rare event would be at
least $1/16>2^{-m}$. Grouping by the high bit is therefore necessary.

For such a grouping, any certificate cylinder contributing positive rare
mass must fix the digit at position~$a$, since otherwise the average is
$1/2$. Fixing a digit outside $S_1$ also gives an average of at least $1/2$. The only possible
positive contribution thus comes from fixing the even digit in $S_1$,
for which $w_b=2^{-a}$. The total probability of all columns making a
positive contribution lies between $4^{-r}$ and $1/4$. Hence
\[
 4^{-r}2^{-a}\le 2^{-m}\le 2^{-a}/4,\qquad m-2r\le a\le m-2.
\]

Conversely, all $2r-1$ positions in this range are realizable. Take
$f=\mathrm{hi}(x_a)$, put $b'=m-a$, and let $q=\lceil b'/2\rceil\le r$.
Choose an event $E$ of probability exactly $2^{2-b'}$ without inspecting
position~$a$. If $b'$ is even, require zeros at $q-1$ other positions.
If $b'$ is odd, require zeros at $q-2$ other positions and one of two
specified digits at one further position. If no digits are specified,
the event is certain.
Set
\[
 g=1\quad\Longleftrightarrow\quad
 (y_a=2,\ E)\ \text{or}\ (y_a=3,\ E^c).
\]
The column marginal is $1/4$ and the probability of the rare event is
$2^{-a}\Pr(E)/4=2^{-m}$. The construction uses only preselected positions
and is valid in all three inspection models. Section~\ref{sec:D.1.2}
now gives $\lceil(2r-1)/(h+1)\rceil$.

\subsubsection{The first bin under the uniform law}\label{sec:D.1.4}

Take $m\ge4$. The first bin includes every grouping that mixes the two
high bit classes, together with all groupings by the high bit at positions
$a\le h+1$. At least $M^3/2$ cells must be retained in the whole table,
and a rectangle has area at most $M^2/4+M/2$. Thus every realization
satisfies
\[
 K\ge\frac{2M}{1+2/M}\ge\frac32 M.
\]

For grouping by the high bit at $2\le a\le h+1$, equation~\eqref{eq:D1}
gives $K\le(2^h+2)M$. The other cases in the bin require at most $6M$
rectangles. Indeed, retaining all cells with an advance in the first two
positions takes $2M+4M$ rectangles. For $a=1$, each column retains the
entire branch with an advance at position~$1$ and half the branch with
equality there, so it retains at least half the partners of each label. For $a\ge2$
and a grouping that mixes the high bit classes, the branch with an advance
at position~$1$ already retains $M/4$ partners of each label in every
column. Only $M/4$ cells in the entire column are discarded, so the quota
is met for each label.

Thus the ratio in the first bin is at most $(2^h+2)/(3/2)\le2^h$.
Grouping the remaining positions into bins of $h+1$ gives the upper
bound $\lceil m/(h+1)\rceil$.

For the lower bound, first take $f=\ell(x_2)$ and $g=\ell(y_2)$.
Retaining just the cells with an advance at position~$1$ gives $K\le2M$.
Next take $a=1+i(h+1)\le m$ for $i=1,2,\ldots$, with
$f=\mathrm{hi}(x_a)$ and $g=\ell(y_a)$. All these observations give the
uniform law on the four output pairs. After every legal history, each of
the two local tables allows one odd and one even column digit for each
row digit. The first example using the high bit, if present, has
$K\ge2^{h+1}M+M/2>2^h\cdot2M$. Section~\ref{sec:D.1.2} separates each
pair of examples using the high bit. We have obtained
$\lceil m/(h+1)\rceil$ examples, no two of which can share a message,
proving the lower bound.

\subsection{Cost bounds and integer witnesses with a fixed set of touched blocks}\label{sec:D.2}

\subsubsection{Accuracy of the direct cover}\label{sec:D.2.1}

Use the realization classes of Section~\ref{sec:5} and $q=P/M$
from~\eqref{eq:A1}. Here we prove the coarse bounds used in
Section~\ref{sec:5.4}. The theorem on integer capacity overhead in
Section~\ref{sec:7.2} also uses the strict bounds of Section~\ref{sec:6.1}.
The bound on each weight and the fact that the largest half of the
weights carry at least half the mass give
\[
 \frac{2S}{3S+1}\le q\le S/2.
\]
For each realization we have
\begin{equation}\tag{D2}\label{eq:D2}
 P+\frac{2M-4P/\sqrt M}{1+2/M}\le K\le P+2M+16.
\end{equation}
The lower bound follows from~\eqref{eq:A3} by relaxing the area bound
$w(M+1-w)$ for a rectangle meeting a block to $wM$. For the upper bound,
take the $2M$ rectangles of Section~\ref{sec:A.2.2} with an advance at
position~$1$, add the $P$ selected rare blocks in full, and finally take
the $16$ additional rectangles at the end of Section~\ref{sec:A.2.3}.
The first advances in the three parts occur at positions $1,a,2$,
respectively, so the parts are disjoint. Only $(0,1)$ and $(1,0)$ fall
short of their quotas in the first part. The other two parts make up
these two deficits, respectively. This upper bound requires no batch
replacement.

Equation~\eqref{eq:D2} has two useful consequences. First, $M\ge4{,}096$
and $q\le\sqrt M/32$, so
\begin{equation}\tag{D3}\label{eq:D3}
 q+1.86\le q+\frac{15/8}{1+2/M}\le K/M\le q+2+16/M\le q+2.01.
\end{equation}
Second, write $X_P=\log(P+2M)$ and $e=C-X_P$. Then
\begin{equation}\tag{D4}\label{eq:D4}
 \begin{gathered}
 e_-\le e\le e_+,\qquad
 e_-=\log(1-4/\sqrt M),\qquad e_+=\log(1+8/M),\\
 \eta_m=e_+-e_-<\frac1{2S}.
 \end{gathered}
\end{equation}
Indeed, by~\eqref{eq:D2} the difference $P+2M-K$ is at most
$(4P/\sqrt M+4)/(1+2/M)$. Dividing by $P+2M$ yields the lower bound.
The upper bound uses $16/(P+2M)\le8/M$. For the last inequality, using
$\ln(1+x)\le x$ and $-\ln(1-y)\le y/(1-y)$ gives
\[
 S\eta_m\le\frac{1/(32S)+1/(4-1/S)}{\ln2}<\frac12
 \qquad(S\ge4).
\]

\subsubsection{Integer crossing points in the narrow class}\label{sec:D.2.2}

For every integer $1\le j<S/2$ there is a realization in $\mathcal F_*$
with $P=jM$. Set $n_0=1$, divide $2S$ as evenly as possible among $j$
entries, and divide $2S-1$ as evenly as possible among the other $S-1-j$
entries. Each entry in the first batch is at least $4$, and each entry in the
second lies between $2$ and $4$. Thus the largest $j$ weights sum to exactly
$2S$. Once each weight is repeated $M$ times, any selection of fewer than
$jM$ blocks falls short of half the mass. Section~\ref{sec:5.1} establishes
the realizability of these weights.

Consequently $u=q=j$. Taking $j_i=4\cdot2^{hi}-3$ in the theorem on
integer capacity overhead in Section~\ref{sec:7.2} gives the required
family of compatible realizations.

\subsubsection{Accuracy as a function of the number of messages}\label{sec:D.2.3}

Put $D=m/2-6$. For $Z=j,P,\mathrm{id}$ and a given $n\ge1$,
equation~\eqref{eq:10} shows that $h_n=\max\{1,\lceil D/n\rceil\}$ is
the smallest feasible positive integer capacity overhead with at most $n$
messages. Thus $0\le E_n^Z\le h_n/2$. If $h_n>1$, the overhead $h_n-1$
is infeasible, so $E_n^Z>(h_n-1)/2$. Combining the two cases gives
\[
 \left|E_n^Z-\frac{m/2-6}{2n}\right|\le\tfrac12
 \qquad(Z=j,P,\mathrm{id}).
\]
This includes the case $m=12$. An overhead of $h=0$ would require exact
recovery of the cost and lies outside the scope of~\eqref{eq:10}.

\section{Certified prediction errors at depth 48}\label{sec:E}

In the depth-$48$ example of Section~\ref{sec:6.2}, take the narrow class
$\mathcal F_*$ with group quotas retaining half of each group.
Here $m=48$ and the column function may inspect at most $23$ positions.
We wish to predict the optimal logarithmic cost $C=\log_2 K$.
Each row of the table gives an interval in bits containing both
$E_n^{\mathrm{id}}$ and $E_n^P$. For $n=1$ both encoders can send only
a constant message, so Proposition~\ref{prop:1} gives
$E_1^{\mathrm{id}}=E_1^P$. For the other rows, the common interval alone
does not determine whether the two errors are exactly equal.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
\shortstack[r]{Maximum number\\of messages $n$} &
\shortstack[r]{Bits in a fixed-length\\summary} &
\shortstack[r]{Error\\lower bound} &
\shortstack[r]{Error\\upper bound}\\
\midrule
1   & 0 & 8.7075213866 & 8.7075213869\\
2   & 1 & 4.3537606930 & 4.3537606933\\
4   & 2 & 2.1768803125 & 2.1768803128\\
8   & 3 & 1.0884391356 & 1.0884391359\\
9   & 4 (partial use) & 0.9674957160 & 0.9674957163\\
16  & 4 & 0.5441799927 & 0.5441799930\\
18  & 5 (partial use) & 0.4837475311 & 0.4837475314\\
32  & 5 & 0.2720814950 & 0.2720814953\\
64  & 6 & 0.1359231530 & 0.1359231533\\
128 & 7 & 0.0677358272 & 0.0677358275\\
\bottomrule
\end{tabular}
\end{center}
For example, with only $3$ summary bits, even the best encoding has
a worst-case error exceeding $1$ bit. A $4$-bit summary allows $16$ messages.
Just $9$ suffice for a prediction tolerance of $1$ bit, and using all
$16$ reduces the error to about $0.54418$ bits. Similarly, $18$ is the
minimum number of messages for a tolerance of $0.5$ bits.
Using all the messages available in a $5$-bit summary further reduces
the error. By the theorem on integer
capacity overhead in Section~\ref{sec:7.2}, the crossing index $j$ suffices
to attain the minimum message count for each of these tolerances.
The numerical intervals in the table apply only to $E_n^{\mathrm{id}}$
and $E_n^P$ at the indicated message counts.

\subsection{Finding the next realizable value exactly}\label{sec:E.1}

Let $M=2^m=256S^2$ and $c=(1-2/\sqrt M)^2$. Arrange the $S$ weights in
nonincreasing order $a_1,\ldots,a_S$, with sum $4S$ and a unique minimum.
Let $j$ be the first index at which the cumulative weight reaches or
exceeds $2S$, and put
\[
 B=a_j,\qquad t=\sum_{i\le j}a_i-2S,\qquad
 u=j-t/B,\qquad P=\lceil Mu\rceil.
\]
By the weight realization lemma in Section~\ref{sec:5.1}, every such
allocation is realizable after restoring the unique minimum to index $0$.
We seek the smallest realizable $u$ strictly greater than a given rational
number $x$.

\paragraph{Last layer and stopping condition.}
The largest realizable value in the narrow class is
\[
 u_{\max}=S/2-1/4.
\]
If $j<S/2$, then $u\le S/2-1$. Now suppose $j=S/2$. If $t=0$, both
halves would have mean $4$. The ordering would then force every weight to
equal $4$, contradicting the uniqueness of the minimum. Thus $t\ge1$.
If $B\le4$, then $t/B\ge1/4$.
If $B\ge5$, then $t\ge j(B-4)$, so $t/B\ge j/5\ge2/5$. The weights
$(3,5,4,\ldots,4)$ attain the upper bound. Hence there is no strict successor
exactly when $x\ge u_{\max}$.

\paragraph{Search within a layer.}
For $x<1$, search layer $1$, whose values are $u=2S/B$ for $B$ from
$2S$ to $2S+3$. Choose the largest $B$ with $2S/B>x$.

For $x\ge1$, set
$j=\lfloor x\rfloor+1$. If $j>S/2$, the search ends.
For $j<S/2$, the integer witnesses in Section~\ref{sec:B.3} ensure that
$u=j>x$ is realizable. For $j=S/2$ and $x<u_{\max}$, the value $u_{\max}$
itself lies in this layer. Thus it suffices to search the current layer.

For the search in these later layers, let $z\in\{1,2,3\}$ be the unique
minimum weight and set $\ell=S-1-j$.
To find the strict successor, maximize $t/B$ in this layer subject to
\[
 \begin{gathered}
 B\ge z+1,\quad 0\le t<B,\quad t/B<j-x,\quad jB\le2S+t,\\
 \ell(z+1)\le2S-z-t\le\ell B.
 \end{gathered}
\]
The first $j-1$ entries are at least $B$ each, with sum $2S+t-B<2S$.
The $\ell$ remaining entries apart from the minimum can be assigned
individually between $z+1$ and $B$. The conditions are therefore necessary
and sufficient.

We have $t\le T_z=2S-z-\ell(z+1)\le2j+1$ and
$B\le(2S-1)/(j-1)$. Skip cases with $T_z<0$. Write $j-x=p/q'>0$ and
enumerate whichever variable has the shorter range.
\begin{itemize}
\item For fixed $t$, take
\[
 B=\max\left(z+1,t+1,\left\lfloor\frac{tq'}{p}\right\rfloor+1,
                    \left\lceil\frac{2S-z-t}{\ell}\right\rceil\right)
\]
and check $jB\le2S+t$. If the check succeeds, this is the smallest
feasible denominator for that $t$.
\item For fixed $B$, take
\[
 t=\min\left(T_z,B-1,\left\lfloor\frac{pB-1}{q'}\right\rfloor\right)
\]
and check $t\ge\max(0,jB-2S,2S-z-\ell B)$. If the check succeeds, this
is the largest feasible excess for that $B$.
\end{itemize}
For the candidates that pass the checks, compare the ratios $t/B$ by
cross multiplication. If none pass, the search is in the last layer with
$x\ge u_{\max}$. Each query examines
$O(\min(j,S/j))=O(\sqrt S)$ candidates, and all comparisons use integers.

\subsection{From rational intervals to actual costs}\label{sec:E.2}

The ideal coordinate is $Y=m+\log_2(2+cu)$. For a rational number $R\ge1$,
start at the leftmost uncovered point $u_i$ and extend an interval of
length $\log_2 R$ to the right in the $Y$ coordinate. Its right endpoint
in the $u$ coordinate is
\[
 x=R(u_i+2/c)-2/c.
\]
Begin at $u_1=2S/(2S+3)$. After each interval, take the smallest
realizable point strictly greater than $x$ as the next left endpoint.
This greedy choice is optimal. Any interval covering the leftmost
uncovered point can be shifted to start there without losing any
point still to be covered. If there is no next point, the proposed ratio
is feasible. If uncovered points remain after $n$ intervals, it is infeasible.

Feasibility is monotone in $R$. For each $n$ in the table, $R=1$ is
infeasible because there are more than $128$ distinct coordinates.
At $R=S+1$ one interval suffices to cover them all. Starting with these
two endpoints, perform binary search on the integer numerators over the
common denominator $2^{46}$, giving a grid of spacing $2^{-46}$. Keep the
left endpoint infeasible and the right endpoint feasible. Stop when the
numerators differ by $1$. The smallest feasible ratio $2^{d_n}$ now lies
between two consecutive dyadic rationals on this grid. Applying
$\tfrac12\log_2 R$ to the endpoints bounds the ideal radius $d_n/2$.
By~\eqref{eq:B1}, the actual optimal error differs from this ideal radius
by less than $7/M$.

The logarithms can also be bounded entirely by rational arithmetic.
Write $R=2^k z$ with $1\le z\le2$ and set $y=(z-1)/(z+1)$. Integrating
the geometric series for $2/(1-y^2)$ term by term gives
\[
 0\le \ln z-2\sum_{i=0}^{N-1}\frac{y^{2i+1}}{2i+1}
 \le \frac{2y^{2N+1}}{(2N+1)(1-y^2)}.
\]
With $N=20$, compute lower and upper bounds for both $\ln z$ and $\ln2$.
To bound the ratio from below, divide the lower bound on the numerator
by the upper bound on the denominator. Reverse the choices for the
upper bound. This gives an enclosure for $\tfrac12\log_2 R$. After
allowing for the deviation $7/M$, round the
decimal endpoints outward and extend each by one additional unit of
$10^{-10}$. This procedure avoids both enumerating all $3{,}488{,}803{,}343$
values of $P$ at depth $48$ and optimizing the full cover for every
realization.

As a separate check, the certification program \texttt{checks/precision\_48.py}
starts at $x=0$ and repeatedly finds the strict successor. For $S=4,16,64,256$,
it finds $12$, $158$, $1{,}515$, and $12{,}994$ points, respectively,
in agreement with the counts in Appendix~\ref{sec:C}. For the first two
sizes the program also generates all quantiles directly from unordered
partitions and checks that the sets agree.

\clearpage
\section{Variable rare-row sets}\label{sec:F}

In the broad class $\mathcal F$ of Section~\ref{sec:5.1}, the row function,
the available column positions, and the set of rows containing rare cells are
all fixed. Here we drop only the last restriction. We retain $m=4k\ge12$, $a=m/2$, $M=2^m$,
$w=2^a=16S$ and $f=\mathrm{hi}(x_a)$. The column function can inspect positions
$a$ through $m-2$, and the joint output law is $\mu_R$. Write $\mathcal
F_{\mathrm{var}}$ for the class of all such realizations. We consider only group
quotas requiring retention of at least half of each group.

\phantomsection\label{cor:F}
\begin{corollaryF}
Arrange the nonnegative integer weights $n_\lambda$ of all $4S$ suffix labels in
nonincreasing order as $a_1,\ldots,a_{4S}$. Let $j$ be the first index at which
the cumulative weight reaches or exceeds $2S$. Then
\begin{equation}\tag{F1}\label{eq:F1}
 \begin{gathered}
 (j+1)M<K<(j+2)M,\\[3pt]
 \boxed{\quad\lceil\log_2 K\rceil=m+\lceil\log_2(2+j)\rceil.\quad}
 \end{gathered}
\end{equation}
Let $P$ be the minimum number of whole blocks needed to retain half the rare
cells. For every positive integer $h$, an overhead of $h$ bits gives
\begin{equation}\tag{F2}\label{eq:F2}
 \boxed{\begin{gathered}
 L_j(h)=L_P(h)=L_{\mathrm{id}}(h)\\[2pt]
 =\left\lceil\frac{m/2-4}{h}\right\rceil.
 \end{gathered}}
\end{equation}
\end{corollaryF}

The formula relating bit width to the crossing index is unchanged, but the range
of possible indices expands. At depth $48$, a $60$-bit permit index still
suffices if and only if the largest $4{,}094$ weights sum to at least $2S$. The
maximum realizable width increases from $68$ to $70$ bits. If we must predict the
real-valued cost to within one bit, the minimum number of messages increases
from nine to ten.

\subsection{Realizable weights and a lower bound}\label{sec:F.1}

Retain the suffix readings $U,V$ and $D_f=4S$ of the main text. Here $S$
continues to denote $w/16$, while the number of positive weights can vary across
realizations. The argument in Section~\ref{sec:5.1} ruling out a column output of
one at $y_a=0,1$ uses only the available positions and the joint law. Thus
\[
 n_\lambda=\#\{v:g(2,\lambda,v)=1\},\qquad
 n_\lambda\ge0,\qquad \sum_{\lambda=0}^{4S-1}n_\lambda=4S.
\]

Conversely, every integer vector satisfying these conditions is realizable. For
each $\lambda$, choose a set $E_\lambda$ of $n_\lambda$ low bit strings. Output
one if $y_a=2$ and $V\in E_U$, or if $y_a=3$ and $V\notin E_U$. Output zero
otherwise. Together the two branches give a column marginal of $1/4$, and the
first gives the rare event probability $2^{-a}/(4D_f)=1/M$. Thus a label has weight zero
precisely when none of its blocks contains a rare cell.

Each label of positive weight still corresponds to $M$ blocks with $w$
rows and $4n_\lambda$ rare columns per block. Put $B=a_j>0$, $v=2S-\sum_{i<j}a_i$,
$u=j-1+v/B$, $P=\lceil Mu\rceil$ and $q=P/M$. Since no weight exceeds $4S$ and
the largest half of the weights carry at least half the mass, $1/2\le u\le
q\le2S$. Following the area argument for the lower bound in~\eqref{eq:D2},
select $P$ rectangles from the cover that meet distinct rare blocks. Each has
area at most $wM$, so
\begin{equation}\tag{F3}\label{eq:F3}
 \frac KM\ge q+\frac{2-4q/w}{1+2/M}
 >2+u-\frac{u}{2S}.
\end{equation}
The strict inequality follows because the middle expression increases with $q$,
while $4u/w=u/(4S)$ and $4/M<u/(4S)$.

\subsection{A cover that allows the rare rows to vary}\label{sec:F.2}

Start with the $2M$ rectangles of Appendix~\ref{sec:A.2.2} for which the first
advance occurs at position~$1$. This initial cover exceeds the $(0,0)$ quota by
$M^2/2$ cells, falls short by $M^2/2$ cells in each of $(0,1)$ and $(1,0)$, and
meets the $(1,1)$ quota.

\paragraph{Meeting the rare-group quota.}
Select $P$ blocks in nonincreasing order of weight, breaking ties arbitrarily.
For each block, enlarge its column set to include every common partner
of its $w$ rows for which the first advance occurs at or before position~$a$.
The enlarged rectangles each have area $w(M-w)$ and have pairwise disjoint
row sets. Enlargement adds no rare cells. The total number $R$ of rare cells
in these rectangles satisfies $M^2/2\le R\le M^2/2+M$, since the last block
selected contains at most $w^2=M$ rare cells.

\paragraph{Removing permits from the ordinary group.}
Of the $M$ original rectangles with $f=0$, remove any $t=\lfloor
3P/(2w)\rfloor$. Since $M/2\le P\le2SM$, we have $48\le t\le3M/16$. Each removed
rectangle lies entirely in $(0,0)$ and has area $M^2/4$. Each enlarged rectangle
overlaps the remaining original rectangles in at most $wM/2$ cells. Hence the
surplus in $(0,0)$ is at least
\[
 \begin{aligned}
 &M^2/2-tM^2/4+Pw(M-w)-PwM/2-R\\
 &\quad\ge PM(w/2-1)-M-tM^2/4\\
 &\quad\ge PM(w/8-1)-M>0.
 \end{aligned}
\]
Here we used $M=w^2$ and $w\ge64$. Both enlargement and removal affect
only cells with row output zero.

\paragraph{Making up the deficit in $(1,0)$.}
When the rare rows can vary, we cannot specify in advance a set of labels
guaranteed to contain no rare cells. Take all $2M$ rectangles with $f=1$ for which the
first advance occurs at position~$2$, and keep only the columns with $g=0$ in
each rectangle. In this layer $f=\mathrm{hi}(y_a)$. Half the columns have
$\mathrm{hi}(y_a)=1$. They include all columns with $g=1$, which constitute one
quarter of all columns. Thus exactly one quarter of all columns have
$\mathrm{hi}(y_a)=1$ and $g=0$. Each such column has $M/4$ partners with first
advance at position~$2$.

After the restriction to these columns, the $2M$ sets have total area
$M^3/16$. For the purpose of ranking the areas, assign area zero to empty
sets. Each area is at most $M^2/16$, so at least $M$ sets are nonempty. The $16$ largest
rectangles have total area at least $16(M^3/16)/(2M)=M^2/2$. They are pairwise
disjoint and also disjoint from the rectangles for an advance at position~$1$
and the enlarged rectangles with row output zero.

Combining these permits gives
\begin{equation}\tag{F4}\label{eq:F4}
 K\le 2M+P-t+16,\qquad
 \frac KM\le 2+\left(1-\frac{3}{2w}\right)q+\frac{17}{M}.
\end{equation}
Since $t\ge17$ and $q<u+1/M$, the first inequality gives $K/M<2+u$. Also
$uB\le2S$, so $u-(j-1)=v/B\ge u/(2S)$. Together with~\eqref{eq:F3}, these
inequalities prove~\eqref{eq:F1}. To determine the bit width alone, removing
$17$ rectangles would suffice and would only increase the surplus in $(0,0)$.
The choice of $t$ above also controls the capacity ratio in the first bin.

\subsection{Minimum number of messages}\label{sec:F.3}

Put $A=\log_2 S=m/2-4$, $R_h=2^h$ and $N=\lceil A/h\rceil$. Use the binning rule
of Section~\ref{sec:7.2} and send the smallest positive integer $i$ with $j+2\le
b_i=(5/2)R_h^i$. Since $b_N\ge5S/2\ge2S+2$, every index falls in a bin. For
$i\ge2$ we still have $b_{i-1}<K/M<b_i$ and can reserve capacity $Mb_i$.

\paragraph{The first bin.}
Allowing the rare rows to vary lets $u$ fall as low as $1/2$, so we need
new bounds on both endpoints of the first bin. Substituting $q=1/2$ into the
increasing lower bound in~\eqref{eq:F3} gives
\[
 \frac KM\ge\frac12+\frac{2-2/w}{1+2/M}
 >\beta,\qquad \beta=\frac52-\frac2w-\frac4M.
\]
In the first bin $q\le j\le(5/2)R_h-2$. By~\eqref{eq:F4} and $R_h\ge2$,
\[
 \begin{aligned}
 \frac{K}{MR_h}
 &\le\frac52-\frac{3}{2w}\left(\frac52-\frac{2}{R_h}\right)+\frac{17}{MR_h}\\
 &\le\frac52-\frac9{4w}+\frac{17}{2M}<\beta.
 \end{aligned}
\]
The gap in the last inequality is $(w-50)/(4M)>0$. Thus we can reserve the
integer capacity $MR_h\beta=R_h(5M/2-2w-4)$ in the first bin. In every bin the
reserved capacity is strictly less than $R_h$ times the optimum.

For example, take $m=12$ and $h=1$, so that $M=4{,}096$, $w=64$ and the first bin
consists of $j\le3$. If a single label carries all the mass, then $P=M/2$ and
the first bound in~\eqref{eq:F4} gives $K\le10{,}208$. The capacity
of $5M=20{,}480$ used for the fixed set of rare rows would exceed $2K$.
Across the entire first bin, $M/2\le
P\le3M$. The lower bound in~\eqref{eq:F3} at $q=1/2$ and integrality give
$K\ge10{,}109$. Since $P-\lfloor3P/(2w)\rfloor$ is nondecreasing, the first
bound in~\eqref{eq:F4} at $P=3M$ gives $K\le20{,}208$. Thus the revised capacity of
$20{,}216$ suffices for every instance in this bin and stays below $2K$
throughout.

\paragraph{Lower bound.}
Take $j_i=4R_h^i-3$ for $0\le i<N$. Since $h(N-1)\le A-1$, all these indices are
at most $2S-3$. Divide $2S$ as evenly as possible among $j_i$ entries, append
$2S$ ones, and fill the remaining entries with zeros. After sorting, the first
$j_i$ weights sum to exactly half the total. Since $j_{i+1}+1\ge R_h(j_i+2)$,
the strict bounds in~\eqref{eq:F1} show that the ratio of optimal capacities for
consecutive instances strictly exceeds $R_h$. Hence at least $N$ messages are
required even with access to the full realization. An encoder given only $j$
attains this minimum, and $j=\lceil P/M\rceil$, proving~\eqref{eq:F2}.

\subsection{Comparison at depth 48}\label{sec:F.4}

Here $S=2^{20}$. The all-ones vector attains $j=2S$, so the maximum width is
$48+\lceil\log_2(2^{21}+2)\rceil=70$ bits. By~\eqref{eq:F1}, $K\le2^{60}$ if and
only if $j\le4{,}094$, where we now sort all $4S$ entries, including any
zeros. By Proposition~\ref{prop:1}, a prediction error of at most one bit
corresponds to $h=2$.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X r r r@{}}
\toprule
Set of rare rows & \shortstack[r]{Maximum\\index $j$} & \shortstack[r]{Maximum permit\\index width (bits)}
 & \shortstack[r]{Minimum messages for\\error at most one bit} \\
\midrule
Fixed, $\mathcal F$ and $\mathcal F_*$ & $S/2$ & 68 & $\lceil18/2\rceil=9$ \\
Variable, $\mathcal F_{\mathrm{var}}$ & $2S$ & 70 & $\lceil20/2\rceil=10$ \\
\bottomrule
\end{tabularx}
\end{center}

In either case, a fixed-length summary requires four bits. The classes $\mathcal
F_{\le k_0}$ in Appendix~\ref{sec:B} still require a fixed set of
rare rows. The counts and error tables in Appendices~\ref{sec:C}
and~\ref{sec:E} apply only to the classes specified there.

\clearpage
\section{Proof of the structure theorem}\label{sec:G}

This proof is independent of the quantile calculations. We use the
notation of Section~\ref{sec:3} to prove the structure theorem in
Section~\ref{sec:3.3}. By Section~\ref{sec:3.1}, every safe rectangle
has a fixed high bit string on at least one side.

\paragraph{Common neighborhoods for a fixed row high bit string.}
Let $u$ be the row high bit string, $S$ the set of row low bit strings,
and $\xi=\max S$. Pad the longest common prefix of $S$ with zeros to
obtain $L$, taking $L=\xi$ for a single row. If $t\ge\xi$, all rows
require $v=u$. If $t<\xi$, all row low bit strings must first differ
from $t$ at the same position, with the larger bit on the row side. This holds exactly
when the first difference $i$ between $t$ and $\xi$ lies in the common
prefix and $\xi_i=1$. For each such position the admissible column low bit strings form an
interval, and these intervals partition $[0,L)$. Thus the common column neighborhood is
\[
 Y=\{(u,t):\xi\le t<M\}
 \cup\{(u\oplus\chi(\xi,t),t):0\le t<L\}.
\]
Because $(u,M-1)$ is a column of the rectangle, every row we add must
have high bit string $u$. The column $(u,\xi)$ excludes $s>\xi$, and
for $s<L$ the column with $t=s$ excludes the corresponding row.
Conversely, all low bit strings
in $[L,\xi]$ have the required common prefix. Thus the common row
neighborhood is exactly
\[
 X=\{(u,s):L\le s\le\xi\}.
\]
A rectangle is maximal precisely when each side is the full common
neighborhood of the other. The possible values of $L$ are zero and
the strings obtained by retaining $\xi$ through a position $j$ with
$\xi_j=1$ and setting all later bits to zero. For each candidate,
padding the longest common prefix of $[L,\xi]$ with zeros recovers
$L$. If $L<\xi$, the endpoints first differ at the first bit changed
from one to zero. If $L=\xi$, the singleton convention applies. This proves
necessity and verifies maximality for every candidate.

\paragraph{Interchanging the two sides and removing duplicates.}
Interchange rows and columns and complement both low bit strings,
sending $s$ to $M-1-s$ and leaving the high bit strings unchanged.
This is a symmetry because $\chi(s,t)=\chi(M-1-t,M-1-s)$. For a fixed
diagonal address, rectangles with a fixed column high bit string give
exactly $j=0$ and all choices with $\xi_j=0$. The two descriptions
coincide only for $j=0$, when both high bit strings equal $u$. With
the row high bit string fixed, the side lengths are $\xi-L+1$ and
$M-\xi+L$, and the only shared low bit string is $\xi$. For $L>0$ the
position of the last retained one gives the last flip layer. Fixing
the column high bit string instead exchanges the side lengths. This
proves the labeling, the uniqueness
of the diagonal cell, and the formula for the sum of the side lengths.

\paragraph{Direct enumeration.}
Fix $u$ and the row count $a$. For $j=0$ the only choice is $\xi=a-1$.
For $j>0$ the shorter side has length at most $w=2^{m-j}$. If the rows
form the shorter side, $\xi_j=1$ and $\xi\bmod w=a-1$. If the columns
form the shorter side, $\xi_j=0$ and $(M-1-\xi)\bmod w=M-a$. The sum
of the side lengths is odd, so the shorter side is unique. Thus with
$z=\min(a,M+1-a)$, layer $j$ gives exactly $2^{j-1}$ possible prefixes
if $w\ge z$ and none otherwise. Multiplying by the $M$ choices of high
bit string gives
\[
 N_a=M\left(1+\sum_{j=1}^{m-\lceil\log_2 z\rceil}2^{j-1}\right),
\]
which is the stated formula. For $a=M/2$ and $a=M/2+1$, there are $2M$
rectangles in each case. Every nonmaximal rectangle lies in a rectangle
of strictly larger area, so this count includes all rectangles of maximum
area. Both row counts occur even when $m=1$.

\paragraph{Kronecker products.}
Suppose that, after arbitrary independent permutations of rows and
columns, $H_m=A\otimes B$ for nonempty zero-one matrices $A,B$, possibly
rectangular. We show that one factor must be $[1]$.

For each high bit string, the upper triangular submatrix defines a
connected bipartite graph. Edges flipping bit $i$ join adjacent high
bit strings, so the entire bipartite graph is connected. On each side
the neighborhoods are pairwise distinct. Columns with low bit string
$M-1$ distinguish rows with
different high bit strings, and the upper triangular table distinguishes
rows with the same high bit string. The column claim follows by symmetry.
Projecting paths onto each factor shows that both factors are connected.
The product form of the neighborhoods rules out zero rows or columns
and repeated neighborhoods on either side of either factor. Since every row of the original
table has degree $M$, the factors have constant row degrees $a,b$ with
$ab=M$. If either factor has row degree one, its row neighborhoods are
distinct singletons. Connectivity and the absence of zero columns then
force that factor to be $[1]$.

Suppose $a,b\ge2$. Two distinct product rows differ in at least one
coordinate, so the number of common columns is at most
\[
 \max\{(a-1)b,\ a(b-1)\}\le M-2.
\]
Yet the rows $(u,0),(u,1)$ of the original table share exactly $M-1$
columns, namely $(u,t)$ for $1\le t<M$. This contradiction proves the
claim independently of the classification of maximal rectangles.
The argument rules out an exact direct product of the full zero-one
relation up to row and column bijections. It leaves open representations
by projections, subgraphs, mixtures, or approximations.

\paragraph{Changing the flip rule.}
The bound on the sum of the side lengths in Section~\ref{sec:3.2}
uses only the identity map on and above the diagonal and the absence
of fixed points below it. Even if each entry below the diagonal uses
an arbitrary fixed-point-free permutation of the high bit strings, a
fixed high bit string and a suitable cut
$[0,\xi]\times[\xi,M-1]$ of the low bit strings still attain the same
maximum area. The full classification can fail.

For example, take $m=2$ and change $\chi(2,1)$ and $\chi(3,0)$ from binary
$10$ to $01$, leaving all other entries unchanged. Writing high and
low bit strings as integers, take
\[
 X=\{(0,2),(3,3)\},\qquad Y=\{(2,0),(1,1)\}.
\]
The exclusive OR of the row high bit strings is $3$. Only $t=0,1$
give this difference between the two flip vectors, with column high
bit strings $2$ and $1$, respectively. Conversely, the two columns admit
only $s=2,3$, with row high bit strings $0$ and $3$,
respectively. Hence each side is the full common neighborhood of the
other. This maximal rectangle has no diagonal cell and its side lengths
sum to only $4<5$. Thus the full classification depends on the rule that determines
the flip from the first difference.

\end{document}